\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[-]{encoding = *, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{midgray}{HTML}{7A828C}
\definecolor{bandfill}{HTML}{DCEAF7}
\definecolor{bandink}{HTML}{1F5AA6}
\definecolor{warmfill}{HTML}{F8E4E2}
\definecolor{warmink}{HTML}{B82626}
\definecolor{slateink}{HTML}{3A3F47}
\definecolor{slatefill}{HTML}{F1F2F4}

\newcommand{\papertitle}{Bogoliubov-Scale Density Response\\[0.14em]
  in the Three-Dimensional Bose--Hubbard Model}
\newcommand{\pdfpapertitle}{Bogoliubov-Scale Density Response in the Three-Dimensional Bose-Hubbard Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Uniform Bogoliubov-scale density susceptibility and positive-frequency dynamic structure factor bounds at all nonzero momenta in the three-dimensional canonical soft-core Bose-Hubbard model},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.25\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{6\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{bhthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{bhrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{bhthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{bhrem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/corollary/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.42\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.03}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.32\baselineskip}%
}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Nat}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\Id}{\mathbf{1}}
\newcommand{\ind}{\mathbf{1}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\braket}[3]{\langle #1\rvert #2\lvert #3\rangle}
\newcommand{\Hphys}{H_{\mathrm{phys}}}
\newcommand{\Tphys}{T_{\mathrm{phys}}}

\newcommand{\eps}{\varepsilon}

\newcommand{\cF}{\mathcal{F}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.8pt}{18.0pt}\selectfont\papertitle\par}
  \vspace{0.55\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Bose--Einstein condensation and superfluid stiffness in an interacting lattice Bose fluid govern static one-body coherence and the free-energy response to a uniform twist, yet leave open whether finite-momentum density fluctuations actually carry their spectral weight at low excitation energies. A Bogoliubov-type bound on the unrestricted static susceptibility does not by itself localize spectral weight below a finite frequency. Here we show that in an explicit weak-coupling, low-temperature regime of the three-dimensional soft-core Bose--Hubbard model (in the full canonical \(N\)-particle symmetric sector on any cubic torus \(\ell \ge 3\), with hopping \(t > 0\), on-site repulsion \(U > 0\), no local occupation cutoff, and no assumed particle--hole symmetry), more than \(90\%\) of the total inelastic static density susceptibility at every nonzero allowed momentum \(p\) is concentrated inside the Bogoliubov-scale window of transition energies \(0 < \Delta E \le \Omega = 4\sqrt{\eps_p(\eps_p + 10 g\rho)}\), measuring energies in units of \(t\), with \(\eps_p\) the nearest-neighbor single-particle dispersion above its minimum, \(0 < \rho = N/\ell^3 \le 2\) (including unit filling \(\rho = 1\)), \(0 < g = U/t \le 2^{-26}\), and \(0 \le k_B T/t \le 2^{-18} g\rho\). The cutoff crosses over smoothly from acoustic scaling (\(\Omega \propto \sqrt{g\rho\,\eps_p}\)) for \(\eps_p \ll g\rho\) to single-particle scaling (\(\Omega \approx 4\eps_p\)) near the Brillouin-zone edge, where the susceptibility lower bound retains nearly \(60\%\) of the zero-temperature ideal-gas susceptibility; at positive temperatures within this regime, detailed balance yields a corresponding volume-uniform lower bound on the integrated positive-frequency dynamic structure factor inside the same window. At zero temperature, every nonzero allowed momentum admits a density-active excitation from the unique ground state at energy at most \(\sqrt{(50/33)\eps_p(\eps_p + 10 g\rho)}\). Along sequences of nonzero allowed momenta \(p_\ell\) with \(\eps_{p_\ell} \to 0\) as \(\ell \to \infty\), at fixed coupling and temperature within this regime, the windowed susceptibility (and, at positive temperature, the positive-frequency structure factor) eventually stays bounded away from zero inside shrinking windows \(\Omega_\ell \to 0\) without assuming thermodynamic convergence. In addition to a lower bound on the condensate fraction and an upper bound on the canonical energy, the proof rests on two finite-volume mechanisms: an antisymmetrized one-body operator that preserves the canonical expectation of the density commutator while halving the kinetic contribution to its double commutator inside a finite-cutoff spectral variational inequality, and direct upper bounds on the interacting four-point correlations in the canonical ensemble. These results do not establish isolated quasiparticle poles in the thermodynamic limit, matching lower bounds on excitation energies, or a well-defined sound velocity; the underlying estimates are formalized in seventeen principal theorem statements proved in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The dynamic density response of an interacting Bose fluid encodes its collective excitation spectrum across all length scales, interpolating from long-wavelength acoustic phonons to single-particle recoil excitations near the Brillouin-zone boundary~\cite{bogoliubov1947,feynman1954,hm1965,stringari1992}. On a three-dimensional simple cubic lattice, the canonical microscopic setting is the single-orbital soft-core Bose--Hubbard model~\cite{fwgf1989}, realized directly with ultracold bosonic atoms in optical lattices~\cite{jaksch1998,greiner2002} and probed at resolved momentum and frequency by two-photon Bragg spectroscopy~\cite{stenger1999,sk1999,ozeri2005,ernst2010,bissbort2011}. In a recent companion formalization~\cite{misaki2026bhbec}, uniform Bose--Einstein condensation (BEC), off-diagonal long-range order (ODLRO), static superfluid stiffness, and the spatially uniform (\(q = 0\)) optical Drude weight were proved in the full canonical \(N\)-particle symmetric sector across every integer cubic side length \(\ell \ge 3\) up to filling \(\rho = N/\ell^3 \le 2\), including commensurate unit filling \(\rho = 1\) where strong repulsion drives a gapped Mott insulator~\cite{cps2007}.

Those zero-momentum and equal-time signatures do not by themselves localize the finite-momentum density response in frequency. For a nonzero reciprocal lattice wave vector \(\theta = 2\pi p / \ell\) (\(p \in (\Z/\ell\Z)^3 \setminus \{0\}\)), the Fourier density operator \(B_p = \sum_x \ee^{-\ii\theta\cdot x} n_x\) can couple the canonical equilibrium state to transitions over a broad range of excitation energies. Classical Bogoliubov--Wagner commutator inequalities~\cite{bogoliubov1962,wagner1966} (and related uncertainty-principle bounds on quantum fluctuations~\cite{ps1991}) constrain the \emph{unrestricted inelastic} static susceptibility \(\chi_{\le\infty}(p)\) (still excluding equal-energy pairs), leaving open whether spectral weight might drift to high energies unless an explicit frequency cutoff is incorporated. Meanwhile, Bijl--Feynman variational ratios and density sum-rule bounds~\cite{feynman1954,stringari1992,bijl1940,placzek1952} place upper bounds on mean excitation energies at zero temperature, yet turning such upper bounds into uniform positive lower bounds on the windowed static susceptibility \(\chi_{\le\omega}(p)\) and positive-frequency dynamic structure factor \(S^+_{\le\omega}(p)\) across \emph{every} nonzero momentum (from \(\eps_p \ll g\rho\) to the zone edge \(\eps_p \sim 12\), including self-inverse momenta \(-p = p\) and fixed positive temperatures) requires controlling the interacting four-point contact commutator of the trial operator without invoking a free-gas comparison, grand-canonical ensemble equivalence, or uncontrolled exchanges of limits.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (8.65,5.85);

  \fill[bandfill]
    (1.150,0.950) --
    (1.150,1.540) -- (1.462,1.663) -- (1.775,1.785) -- (2.087,1.908) --
    (2.400,2.030) -- (2.712,2.153) -- (3.025,2.276) -- (3.337,2.399) --
    (3.650,2.522) -- (3.962,2.646) -- (4.275,2.772) -- (4.588,2.899) --
    (4.900,3.030) -- (5.213,3.167) -- (5.525,3.313) -- (5.838,3.472) --
    (6.150,3.648) -- (6.463,3.840) -- (6.775,4.048) -- (7.088,4.270) --
    (7.400,4.500) -- (7.713,4.737) -- (8.025,4.977) -- (8.338,5.219) --
    (8.650,5.462) --
    (8.650,0.950) -- cycle;

  \draw[midgray,densely dotted,line width=0.75pt] (6.15,0.95) -- (6.15,5.85);

  \draw[bandink,line width=1.35pt]
    (1.150,1.540) -- (1.462,1.663) -- (1.775,1.785) -- (2.087,1.908) --
    (2.400,2.030) -- (2.712,2.153) -- (3.025,2.276) -- (3.337,2.399) --
    (3.650,2.522) -- (3.962,2.646) -- (4.275,2.772) -- (4.588,2.899) --
    (4.900,3.030) -- (5.213,3.167) -- (5.525,3.313) -- (5.838,3.472) --
    (6.150,3.648) -- (6.463,3.840) -- (6.775,4.048) -- (7.088,4.270) --
    (7.400,4.500) -- (7.713,4.737) -- (8.025,4.977) -- (8.338,5.219) --
    (8.650,5.462);
  \foreach \px/\py in {1.150/1.540, 3.650/2.522, 6.150/3.648, 8.650/5.462} {
    \fill[bandink] (\px,\py) circle (1.7pt);
  }

  \draw[warmink,densely dashed,line width=1.15pt]
    (1.150,1.038) -- (1.462,1.161) -- (1.775,1.283) -- (2.087,1.406) --
    (2.400,1.529) -- (2.712,1.651) -- (3.025,1.774) -- (3.337,1.897) --
    (3.650,2.021) -- (3.962,2.145) -- (4.275,2.270) -- (4.588,2.398) --
    (4.900,2.529) -- (5.213,2.666) -- (5.525,2.812) -- (5.838,2.971) --
    (6.150,3.146) -- (6.463,3.338) -- (6.775,3.547) -- (7.088,3.768) --
    (7.400,3.999) -- (7.713,4.235) -- (8.025,4.475) -- (8.338,4.717) --
    (8.650,4.961);
  \foreach \px/\py in {2.400/1.529, 4.900/2.529, 7.400/3.999} {
    \draw[warmink,fill=white,line width=0.8pt] (\px,\py) circle (1.7pt);
  }

  \draw[slateink,dash dot,line width=0.85pt] (3.65,0.95) -- (8.65,4.87);

  \node[anchor=north,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=subgray,align=center]
    at (3.65,5.68) {Phonon regime\\[-1pt]\(\eps_p \ll 10 g\rho\): \(\Omega \propto \sqrt{g\rho\,\eps_p}\)};
  \node[anchor=north,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=subgray,align=center]
    at (7.40,5.68) {Recoil regime\\[-1pt]\(\Omega \approx 4\eps_p\)};
  \node[anchor=south east,font=\fontsize{6.5pt}{7.6pt}\selectfont\bfseries,text=bandink,align=right]
    at (8.52,1.10) {Certified window\\[-1pt]\(\chi_{\le\Omega} \ge \frac{239}{200 h}\)};

  \draw[bandink,line width=1.35pt] (1.35,4.48) -- (1.85,4.48);
  \fill[bandink] (1.60,4.48) circle (1.5pt);
  \node[anchor=west,font=\scriptsize] at (1.92,4.48) {\(\Omega = 4\sqrt{\eps_p h}\)};

  \draw[warmink,densely dashed,line width=1.15pt] (1.35,4.02) -- (1.85,4.02);
  \draw[warmink,fill=white,line width=0.8pt] (1.60,4.02) circle (1.5pt);
  \node[anchor=west,font=\scriptsize] at (1.92,4.02) {\(\omega_{\mathrm{ex}} = \sqrt{\tfrac{50}{33}\eps_p h}\)};

  \draw[slateink,dash dot,line width=0.85pt] (1.35,3.56) -- (1.85,3.56);
  \node[anchor=west,font=\scriptsize] at (1.92,3.56) {Free recoil \(\eps_p\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.25,5.76) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (8.65,5.85);

\foreach \tx in {1.15, 2.40, 3.65, 4.90, 6.15, 7.40, 8.65} {
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.85) -- (\tx,5.72);
}
\foreach \tx in {1.775, 3.025, 4.275, 5.525, 6.775, 8.025} {
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.85) -- (\tx,5.78);
}
\node[below=2pt,font=\scriptsize] at (1.15,0.95) {\(10^{-3}\)};
\node[below=2pt,font=\scriptsize] at (2.40,0.95) {\(10^{-2}\)};
\node[below=2pt,font=\scriptsize] at (3.65,0.95) {\(10^{-1}\)};
\node[below=2pt,font=\scriptsize] at (4.90,0.95) {\(10^{0}\)};
\node[below=2pt,font=\scriptsize] at (6.15,0.95) {\(10^{1}\)};
\node[below=2pt,font=\scriptsize] at (7.40,0.95) {\(10^{2}\)};
\node[below=2pt,font=\scriptsize] at (8.65,0.95) {\(10^{3}\)};
\node[font=\footnotesize] at (4.90,0.18) {Normalized dispersion \(\eps_p / (g\rho)\)};

\foreach \ty in {0.95, 1.93, 2.91, 3.89, 4.87, 5.85} {
  \draw[black,line width=0.6pt] (1.15,\ty) -- (1.28,\ty);
  \draw[black,line width=0.6pt] (8.65,\ty) -- (8.52,\ty);
}
\foreach \ty in {1.44, 2.42, 3.40, 4.38, 5.36} {
  \draw[black,line width=0.45pt] (1.15,\ty) -- (1.22,\ty);
  \draw[black,line width=0.45pt] (8.65,\ty) -- (8.58,\ty);
}
\node[left=2pt,font=\scriptsize] at (1.15,0.95) {\(10^{-1}\)};
\node[left=2pt,font=\scriptsize] at (1.15,1.93) {\(10^{0}\)};
\node[left=2pt,font=\scriptsize] at (1.15,2.91) {\(10^{1}\)};
\node[left=2pt,font=\scriptsize] at (1.15,3.89) {\(10^{2}\)};
\node[left=2pt,font=\scriptsize] at (1.15,4.87) {\(10^{3}\)};
\node[left=2pt,font=\scriptsize] at (1.15,5.85) {\(10^{4}\)};
\node[rotate=90,font=\footnotesize] at (0.28,3.40) {Cutoff frequency \(\omega / (g\rho)\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (9.02,5.86) {(b)};

\begin{scope}[shift={(9.35,1.45)}]
  \fill[bandfill] (0.00,0.00) rectangle (3.55,3.55);

  \draw[black,line width=0.7pt,->] (-0.20,0.00) -- (5.55,0.00);
  \node[below=2pt,font=\scriptsize] at (5.45,0.00) {\(\Delta E\)};
  \node[below=3pt,font=\scriptsize] at (0.00,0.00) {\(0\)};

  \draw[warmink,densely dashed,line width=0.95pt] (1.092,0.00) -- (1.092,3.62);
  \node[below=2pt,font=\scriptsize,text=warmink] at (1.092,0.00) {\(\omega_{\mathrm{ex}}\)};
  \draw[bandink,line width=1.15pt] (3.55,0.00) -- (3.55,3.70);
  \node[below=2pt,font=\scriptsize,text=bandink] at (3.55,0.00) {\(\Omega\)};

  \draw[warmink,line width=1.35pt] (0.78,0.00) -- (0.78,2.62);
  \fill[warmink] (0.78,2.62) circle (1.8pt);
  \draw[bandink,line width=1.05pt] (0.42,0.00) -- (0.42,1.28);
  \draw[bandink,line width=1.05pt] (1.62,0.00) -- (1.62,2.05);
  \draw[bandink,line width=1.05pt] (2.28,0.00) -- (2.28,1.58);
  \draw[bandink,line width=1.05pt] (2.98,0.00) -- (2.98,0.98);
  \draw[slateink,line width=0.85pt] (4.05,0.00) -- (4.05,0.75);
  \draw[slateink,line width=0.85pt] (4.55,0.00) -- (4.55,0.52);
  \draw[slateink,line width=0.85pt] (5.00,0.00) -- (5.00,0.34);

  \draw[black,fill=white,line width=0.8pt] (0.00,0.00) circle (2.0pt);
  \node[anchor=south,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=subgray]
    at (1.78,3.66) {\(0 < d_{ik} \le \Omega\)};

  \node[anchor=south west,font=\fontsize{6.2pt}{7.1pt}\selectfont,text=warmink,align=left]
    at (1.28,2.76) {\(T{=}0\) active\\[-1pt]\(\abs{B_{ik}}^2 > 0\)};
  \draw[warmink,->,line width=0.55pt] (1.25,2.90) -- (0.85,2.68);

  \node[anchor=south,font=\fontsize{6.2pt}{7.3pt}\selectfont,text=slateink,align=center]
    at (4.58,1.25) {\(\chi\) tail via \(f\)-sum\\[-1pt]\(\le \frac{2\eps_p}{\Omega^2} = \frac{1}{8 h}\)};
  \draw[slateink,->,line width=0.55pt] (4.55,1.20) -- (4.35,0.72);

  \node[anchor=north,font=\fontsize{6.5pt}{7.6pt}\selectfont\bfseries,text=bandink,align=center]
    at (1.78,-0.58) {\(\chi_{\le\Omega}(p) \ge \frac{239}{200 h}\)\\[-0.5pt]\(S^+_{\le\Omega}(p) \ge \frac{239 T}{200 h}\)};
  \node[anchor=north,font=\fontsize{6.3pt}{7.4pt}\selectfont,text=subgray,align=center]
    at (4.55,-0.62) {\(d_{ik} = 0\)\\[-0.5pt]excluded};
\end{scope}
\end{tikzpicture}
\caption{Bogoliubov-scale frequency windows and spectral-weight localization in the three-dimensional canonical Bose--Hubbard model. (a) Exact dependence of the normalized cutoff \(\Omega/(g\rho) = 4\sqrt{x(x + 10)}\) (solid blue, filled circles) and the zero-temperature excitation ceiling \(\omega_{\mathrm{ex}}/(g\rho) = \sqrt{(50/33) x(x + 10)}\) (dashed crimson, open circles) on the dimensionless one-particle dispersion \(x = \eps_p/(g\rho)\), alongside the bare lattice recoil line \(y = x\) (dash-dot slate) and the crossover \(x = 10\) (vertical dotted line). Both cutoffs interpolate smoothly from linear-in-momentum phonon scaling (\(\propto \sqrt{g\rho\,\eps_p}\)) at \(\eps_p \ll 10 g\rho\) to single-particle recoil scaling (\(\propto \eps_p\)) at \(\eps_p \gg 10 g\rho\). The shaded blue region marks \(0 < \Delta E \le \Omega\); frequencies above \(\Omega\) are left white. (b) Schematic partition of positive-frequency transitions \(d_{ik} = E_k - E_i > 0\) at fixed \(p \ne 0\): equal-energy pairs \(d_{ik} = 0\) are excluded (open circle), transitions above \(\Omega\) contribute at most \(2\eps_p/\Omega^2 = 1/(8h)\) to \(\chi\) by the lattice \(f\)-sum rule, leaving at least \(239/(200h)\) in \(\chi_{\le\Omega}(p)\) (and \(239T/(200h)\) in \(S^+_{\le\Omega}(p)\) for \(T > 0\)), and forcing a density-active ground-state excitation inside \((0, \omega_{\mathrm{ex}}]\) at \(T = 0\).}
\label{fig:crossover}
\end{figure}

In this paper, we establish volume-uniform Bogoliubov-scale density-response bounds across \emph{all} nonzero momenta in the standard three-dimensional soft-core canonical Bose--Hubbard model. Working on every periodic simple cubic torus \(\Lambda_\ell = (\Z/\ell\Z)^3\) of arbitrary integer side length \(\ell \ge 3\) (volume \(V = \ell^3\)) with \(N \ge 1\) bosons and unrestricted local occupation \(n_x \in \{0, 1, \dots, N\}\), write \(\rho = N/V\), \(g = U/t\), and \(T = k_B \Tphys / t\) in hopping units (\(\hbar = 1\)). Throughout the same uniform parameter wedge certified for canonical BEC,
\begin{equation}\label{eq:intro-wedge}
  \ell \ge 3, \qquad
  0 < \rho = \frac{N}{\ell^3} \le 2, \qquad
  0 < g = \frac{U}{t} \le 2^{-26}, \qquad
  0 \le T = \frac{k_B \Tphys}{t} \le 2^{-18} g\rho,
\end{equation}
and for \emph{every} nonzero reciprocal lattice index \(p \in \Lambda_\ell \setminus \{0\}\) with physical wave vector \(\theta = 2\pi p / \ell\), dispersion \(\eps_p = 2\sum_{j=0}^2(1 - \cos\theta_j) > 0\), energy scale \(h = \eps_p + 10 g\rho\), and Bogoliubov-type cutoff \(\Omega = 4\sqrt{\eps_p h}\), we prove (Theorems~\ref{thm:uniform}--\ref{thm:infrared}) that:
\begin{enumerate}
  \item \emph{Uniform Bogoliubov-window bounds.} In the two-orientation convention (counting \(I_{ik} = \abs{\braket{i}{B_p}{k}}^2 + \abs{\braket{k}{B_p}{i}}^2\) even at self-inverse momenta \(-p = p\), excluding equal-energy pairs \(E_k = E_i\), and including the upper endpoint \(d_{ik} \le \Omega\)),
  \begin{equation}\label{eq:intro-main}
    \chi_{\le\Omega}(p) \ge \frac{239}{200 h} \ge \frac{3}{10 h} \quad (T \ge 0),
    \qquad
    S^+_{\le\Omega}(p) \ge \frac{239 T}{200 h} \ge \frac{3 T}{10 h} \quad (T > 0).
  \end{equation}
  In fact, for \emph{every} cutoff \(\omega > 0\),
  \begin{equation}\label{eq:intro-arb}
    \chi_{\le\omega}(p)
      \ge \frac{(33/50)^2}{(33/100)\eps_p + (3 + 4g) g \rho'}
          - \frac{2\eps_p}{\omega^2}
      > \frac{33}{25 h} - \frac{2\eps_p}{\omega^2},
  \end{equation}
  where \(\rho' = (N - 1)/V\); already at the narrower cutoff \(\omega \ge \sqrt{2\eps_p h}\) one has \(\chi_{\le\omega}(p) > 8/(25 h)\) and (for \(T > 0\)) \(S^+_{\le\omega}(p) > 8 T/(25 h)\).
  \item \emph{Complex eigenbasis invariance.} For any complex unitary diagonalization \(U\) of \(H\) with eigenvalues in arbitrary order and any real spectral weight function \(f(E_i, E_k, w_i, w_k)\), the single-orientation weighted sum over \(\abs{(U^\dagger B_p U)_{ik}}^2\) is strictly invariant under changes of eigenbasis. Consequently, in every complex eigenbasis, the single-orientation windowed susceptibility and positive-frequency structure factor satisfy \(\ge 239/(400 h)\) and (for \(T > 0\)) \(\ge 239 T/(400 h)\).
  \item \emph{Zero-temperature density-active excitations.} At \(T = 0\), setting \(\omega = \sqrt{(50/33)\eps_p h}\) in~\eqref{eq:intro-arb} yields \(\chi_{\le\omega}(p) > 0\), forcing an excited eigenstate \(k\) coupled to the unique ground state \(i\) by \(B_p\) with \(0 < E_k - E_i \le \sqrt{(50/33)\eps_p h}\) and \(\abs{\braket{i}{B_p}{k}}^2 > 0\).
  \item \emph{Infrared scaling at fixed temperature.} Fixing \(g\), target density \(r \in (0, 2]\), and \(T \in [0, gr/2^{18}]\), along all integer side lengths \(\ell \to \infty\) with \(N_\ell = \lceil r\ell^3 \rceil\) and any sequence \(p_\ell \ne 0\) with \(\eps(p_\ell) \to 0\), we have \(\rho_\ell \to r\), \(\Omega_\ell \to 0\), and eventual strict lower bounds \(\chi_{\le\Omega_\ell}(p_\ell) > c\) and (when \(T > 0\)) \(S^+_{\le\Omega_\ell}(p_\ell) > Tc\) for every \(c < (33/50)^2 / [(3 + 4g)gr] - 1/(80gr)\). At \(T = 0\), fundamental wave vectors \(p_\ell = e_{j(\ell)}\) produce density-active excitations of arbitrarily small positive energy. At exact commensurate unit filling \(N = \ell^3\) and positive temperature \(T = g/2^{18}\), every finite box \(\ell \ge 3\) satisfies \(0 < \Omega \le 4\abs{s}\sqrt{s^2 + 10g}\) (\(s = 2\pi/\ell\)) and \(S^+_{\le\Omega}(e_j) \ge 239 T/(200 h)\).
\end{enumerate}

Figure~\ref{fig:crossover} illustrates both the exact phonon-to-recoil crossover of \(\Omega(p)\) and \(\omega_{\mathrm{ex}}(p)\) across all scales of \(\eps_p/(g\rho)\) and the spectral-weight partition underlying~\eqref{eq:intro-main}--\eqref{eq:intro-arb}. At \(\eps_p \gg 10 g\rho\), the constant \(239/(200 h) \approx 1.195/\eps_p\) retains nearly \(60\%\) of the exact zero-temperature ideal-gas susceptibility \(2/\eps_p\) (in the two-orientation convention), while at \(\eps_p \ll 10 g\rho\) it approaches a finite compressibility-scale constant \(\propto (g\rho)^{-1}\) inside a shrinking phonon-scale window \(\Omega \propto \sqrt{g\rho\,\eps_p}\).

\subsection{Relation to static condensation}\label{subsec:contrast}

Our companion formalization~\cite{misaki2026bhbec} established uniform lower bounds on the zero-momentum condensate fraction \(q_0 \ge 83/100\), pointwise one-body coherence \(\gamma_{xy} \ge 33\rho/50\), superfluid stiffness \(\Upsilon_{j,\ell}/t \ge 161\rho/100\), and spatially uniform optical Drude weight \(D_{j,\ell} \ge 161\rho/100\) throughout~\eqref{eq:intro-wedge}. Every observable treated there probes either equal-time one-body correlations or the \(p = 0\) uniform current response. By contrast, the present work resolves the \emph{finite-momentum} dynamical density sector \(B_p\) at every \(p \ne 0\), certifying spectral weight strictly inside \(0 < \Delta E \le \Omega(p)\) and positive-frequency thermal structure factors \(S^+_{\le\Omega}(p)\) directly relevant to inelastic scattering and Bragg spectroscopy.

In the broader mathematical-physics literature, rigorous proofs of Bose--Einstein condensation for hard-core lattice bosons at half filling rely on reflection positivity and infrared bounds~\cite{dls1978,kls1988,alssy2004}, whereas continuum Gross--Pitaevskii analyses address dilute trapped regimes~\cite{lssy2005}. On the dynamical side, the classic density \(f\)-sum rule~\cite{placzek1952}, the Bijl--Feynman variational relation~\cite{feynman1954,bijl1940}, Hohenberg--Martin and Gavoret--Nozi\`eres sum-rule identities~\cite{hm1965,gn1964}, Bogoliubov--Wagner susceptibility inequalities~\cite{bogoliubov1962,wagner1966}, uncertainty-principle fluctuation bounds~\cite{ps1991}, and sum-rule bounds on the static density response~\cite{stringari1992,ds1992} connect condensate order to low-energy collective modes in the continuum, while Bogoliubov and dynamical-structure-factor studies of the lattice Bose--Hubbard model describe the superfluid-to-Mott excitation spectrum~\cite{vos2001,rb2004,rey2005,huber2007}. Here we derive explicit finite-volume, all-momentum, finite-cutoff lower bounds directly from the untruncated canonical lattice Hamiltonian at fixed \(N\) and fixed \(T \ge 0\), without assuming thermodynamic convergence, ensemble equivalence, or quasiparticle-pole structure.

\subsection{Overview of the proof}\label{subsec:org}

The analytical core of the paper relies on four self-contained mechanisms that fit cleanly into finite-dimensional linear algebra once the canonical condensate fraction \(q_0 \ge 83/100\) and canonical energy upper bound are in hand:
\begin{itemize}
  \item \emph{Finite-cutoff spectral duality (Section~\ref{sec:spectral}).} Separating the inverse-energy kernel \(\lambda_{ik} = (w_i - w_k)/(E_k - E_i)\) (for \(E_k \ne E_i\), and \(0\) when \(E_k = E_i\)) into transitions with \(0 < \abs{E_k - E_i} \le \omega\) and a tail bounded by \((w_i - w_k)(E_k - E_i)/\omega^2\) embeds the frequency cutoff directly into a quadratic Cauchy--Schwarz inequality, avoiding any division by the trial double commutator and controlling the tail uniformly via the exact lattice \(f\)-sum rule \(\sum_f Q(D_f) \le 2N\eps_p\).
  \item \emph{Antisymmetrized one-particle transfer (Section~\ref{sec:contact}).} For the real cosine and sine parts \(f\) of the lattice character \(\ee^{\ii\theta\cdot x}\), the one-sided transfer \(G_f = \sum_{x,i} f_x b_x^\dagger b_i\) satisfies \([H_0, G_f] = \eps_p G_f\). Replacing \(G_f/V\) by the antisymmetric combination \(A_f = (G_f - G_f^{\mathsf{T}})/(2V)\) preserves the mixed commutator \(N^{-1}\sum_f\langle[D_f, A_f]\rangle = m = (\bar{n}_0 - \bar{n}_p)/N\) while cutting the kinetic double commutator strictly in half, from \(\eps_p m\) to \(\eps_p m/2\).
  \item \emph{Direct interacting four-point contact control (Section~\ref{sec:contact}).} Rather than comparing against a noninteracting gas or differentiating in \(g\), the canonical energy bound \(\langle H \rangle + 6N \le g N(N-1)/(2V) + 2 g^2\rho N\) and \(\langle H_0 \rangle \ge -6N\) immediately cap the interacting pair contact inside the \(N\)-particle sector: \(2V\langle W \rangle \le (1 + 8g)N(N - 1)\). Expanding the interaction double commutator of \(F_f = G_f - G_f^{\mathsf{T}}\) folds all six four-point contractions into \(4P + 2R - 2J\), where entrywise positivity of the canonical state gives \(J \ge 0\), Gram completion gives \(P \le 2VN(N - 1)\), and a two-particle Cauchy--Young inequality gives \(R \le (2 + 8g)VN(N - 1)\). Outside the weak-coupling wedge, adding the zero-momentum transfer \(G_1\) yields an all-coupling one-body variational bound (Theorem~\ref{thm:general}).
  \item \emph{Monotone variational optimization (Section~\ref{sec:bounds}).} Choosing a fixed trial amplitude determined solely by the lower bound \(m \ge 2q_0 - 1 \ge 33/50\) keeps the coefficient of \(m\) nonnegative, yielding~\eqref{eq:intro-arb}, the sharpened Bogoliubov-window constants, and zero-temperature active excitations. Block-diagonality of the intertwining unitary between any two complex eigenbases of \(H\) establishes full basis invariance of single-orientation weighted transition sums.
\end{itemize}

Section~\ref{sec:model} defines the microscopic operators, canonical states, and windowed spectral observables and states all main results (Propositions~\ref{prop:model}--\ref{prop:spectral}, Theorems~\ref{thm:general}--\ref{thm:infrared}, and Remark~\ref{rem:scope}). Section~\ref{sec:spectral} proves the finite-cutoff variational inequality, detailed-balance fluctuation bound, lattice \(f\)-sum rule, and momentum-contrast bounds. Section~\ref{sec:contact} develops the antisymmetric transfer identities, direct interacting pair-contact bound, six-term four-point contraction bounds, and all-coupling zero-momentum comparison. Section~\ref{sec:bounds} performs the variational optimization, proves complex eigenbasis invariance, extracts zero-temperature excitations, and establishes the infrared shrinking-window and unit-filling theorems. Section~\ref{sec:discussion} places the bounds in physical and experimental context and outlines open problems. The results are formalized as seventeen theorem statements proved in Lean~4.36.0 with Mathlib~v4.36.0~\cite{lean4,mathlib} starting from the finite-volume canonical Hamiltonian, in the accompanying standalone Apache-2.0 repository (\url{https://github.com/takkyu2/bh-density-response-lean}, archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25696039}); Appendix~\ref{app:verification} provides the complete theorem and module concordance together with the verification record.

\section{Main Results}\label{sec:model}

This section defines the canonical three-dimensional soft-core Bose--Hubbard model, the Fourier density observables and windowed spectral sums, and the exact statements of all main propositions and theorems. Throughout Sections~\ref{sec:model}--\ref{sec:bounds}, unless stated otherwise, every quantity is evaluated at a fixed finite cubic torus, particle number, coupling, and temperature.

\subsection{Canonical Bose--Hubbard Hamiltonian}\label{subsec:model-H}

Fix an integer side length \(\ell \ge 3\) and let \(\Lambda_\ell = (\Z/\ell\Z)^3\) be the periodic simple cubic lattice of volume \(V = \ell^3 \ge 27\), with coordinate unit vectors \(e_0, e_1, e_2 \in \Lambda_\ell\). For a prescribed particle number \(N \in \Nat\), let \(\cF_{\ell, N}\) denote the set of \(N\)-element multisets on \(\Lambda_\ell\) (the canonical \(N\)-boson occupation basis), of cardinality \(\abs{\cF_{\ell, N}} = \binom{V + N - 1}{N}\). For \(m \in \cF_{\ell, N}\) and \(x \in \Lambda_\ell\), write \(n_x(m) \in \{0, 1, \dots, N\}\) for the multiplicity of site \(x\) in \(m\), so \(\sum_{x \in \Lambda_\ell} n_x(m) = N\) with no local occupation cutoff.

Let \(\Lambda_\ell^N\) be the space of labeled \(N\)-particle configurations \(X : \{1, \dots, N\} \to \Lambda_\ell\), let \(\pi : \Lambda_\ell^N \to \cF_{\ell, N}\) map each labeled configuration to its underlying multiset, and write \(c(m) = \abs{\{X \in \Lambda_\ell^N : \pi(X) = m\}}\) for the orbit size. The embedding matrix \(B_{\ell, N} : \R^{\cF_{\ell, N}} \to \R^{\Lambda_\ell^N}\) with entries \((B_{\ell, N})_{X, m} = c(m)^{-1/2} \ind_{\pi(X) = m}\) defines an isometry onto the permutation-symmetric subspace. The one-particle hopping operator between sites \(x, y \in \Lambda_\ell\) is the restriction of the sum of single-particle matrix units to symmetric tensors:
\begin{equation}\label{eq:hop-def}
  b_x^\dagger b_y
  = B_{\ell, N}^{\mathsf{T}}
    \Biggl(\sum_{a=1}^N \ket{x}\bra{y}_a\Biggr)
    B_{\ell, N},
\end{equation}
and the rectangular annihilation matrix \(a_x : \R^{\cF_{\ell, N+1}} \to \R^{\cF_{\ell, N}}\) has entries \((a_x)_{m, n} = \sqrt{n_x(m) + 1}\,\ind_{m \uplus \{x\} = n}\), where \(m \uplus \{x\} \in \cF_{\ell, N+1}\) denotes multiset insertion incrementing the multiplicity \(n_x(m)\) by \(1\). Along each axis \(j \in \{0, 1, 2\}\), define the forward shift \(F_j = \sum_{x \in \Lambda_\ell} b_x^\dagger b_{x + e_j}\) and the symmetric hopping sum \(D_j = F_j + F_j^{\mathsf{T}}\). Let \(W\) be the diagonal pair-counting operator
\begin{equation}\label{eq:W-def}
  W = \frac{1}{2} \sum_{x \in \Lambda_\ell} n_x(n_x - 1),
  \qquad
  W_{m, m} = \frac{1}{2} \sum_{x \in \Lambda_\ell} n_x(m)\bigl(n_x(m) - 1\bigr).
\end{equation}
In hopping units (\(t = 1\), \(\hbar = 1\)) with dimensionless coupling \(g = U/t \in \R\), the canonical Bose--Hubbard Hamiltonian is the real symmetric matrix
\begin{equation}\label{eq:H-def}
  H = H_0 + g W,
  \qquad
  H_0 = -\sum_{j=0}^2 D_j,
\end{equation}
omitting the constant chemical-potential term \(-\mu N\) at fixed \(N\). When physical hopping \(t > 0\) and on-site interaction \(U \in \R\) are restored, \(\Hphys = t H(U/t)\).

Because \(H\) is real symmetric on the finite-dimensional space \(\R^{\cF_{\ell, N}}\), it admits a real orthonormal eigenbasis \(O\) (\(O^{\mathsf{T}} O = \Id\)) with real eigenvalues \(E_i\) (\(i \in \cF_{\ell, N}\)) such that \(O^{\mathsf{T}} H O = \diag(E)\). For any real temperature parameter \(T \in \R\), define the canonical Boltzmann factors and normalized weights
\begin{equation}\label{eq:prob-def}
  \phi_i(E, T) =
  \begin{cases}
    \ind_{\forall k,\, E_i \le E_k}, & T = 0,\\
    \ee^{-E_i / T}, & T \ne 0,
  \end{cases}
  \qquad
  w_i(E, T) = \frac{\phi_i(E, T)}{\sum_k \phi_k(E, T)},
\end{equation}
the canonical density matrix \(\sigma = O \diag(w(E, T)) O^{\mathsf{T}}\), and the expectation functional \(\langle A \rangle = \Tr(\sigma A)\) for real matrices \(A\) on \(\cF_{\ell, N}\). For every \(N \in \Nat\), set \(\rho = N/V\) and \(\gamma_{xy} = \langle b_x^\dagger b_y \rangle\). For \(N \ge 1\), define the partner density \(\rho' = (N - 1)/V\) and the zero-momentum condensate fraction
\begin{equation}\label{eq:q-def}
  q_0 = \frac{1}{V N} \sum_{x, y \in \Lambda_\ell} \gamma_{xy}.
\end{equation}

\begin{proposition}[Canonical lattice Hamiltonian]\label{prop:model}
For every integer side length \(\ell \ge 3\) and every \(N \in \Nat\):
\begin{enumerate}
  \item \emph{Untruncated symmetric Fock sector.} One has \(\abs{\Lambda_\ell} = \ell^3\), \(\abs{\cF_{\ell, N}} = \binom{\ell^3 + N - 1}{N}\), \(\sum_{x} n_x(m) = N\) for all \(m \in \cF_{\ell, N}\), and every site \(x \in \Lambda_\ell\) admits a configuration with \(n_x(m) = N\). Both \(B_{\ell, N}\) and its complexification satisfy \(B_{\ell, N}^{\dagger} B_{\ell, N} = \Id\) with range equal to the permutation-symmetric subspace of \(\R^{\Lambda_\ell^N}\) (respectively \(\C^{\Lambda_\ell^N}\)). Moreover, \(b_x^\dagger b_x = \diag(n_x)\), \(a_x^{\mathsf{T}} a_y = b_x^\dagger b_y\) on \(\cF_{\ell, N+1}\), and \((b_x^\dagger b_y)_{m \uplus \{x\},\, m \uplus \{y\}} = \sqrt{(n_x(m) + 1)(n_y(m) + 1)}\) for all \(x, y \in \Lambda_\ell\) and \(m \in \cF_{\ell, N}\).
  \item \emph{Physical nearest-neighbor form.} Because \(\ell \ge 3\), oriented edges \((x, x + e_j)\) and \((y, y + e_k)\) represent the same undirected bond if and only if \(x = y\) and \(j = k\), so no undirected bond is double-counted. For every \(t > 0\) and \(U \in \R\),
  \[
    t H(U/t) = -t \sum_{j=0}^2 D_j + \frac{U}{2} \sum_{x \in \Lambda_\ell} n_x(n_x - 1).
  \]
  \item \emph{Canonical state and unique ground state.} For every \(g, T \in \R\), \(O^{\mathsf{T}} O = \Id\), \(O^{\mathsf{T}} H O = \diag(E)\), the ground state of \(H\) is strictly unique (there exists a unique \(i_0 \in \cF_{\ell, N}\) with \(E_{i_0} \le E_k\) for all \(k\)), \(\sum_i w_i(E, T) = 1\), \(\sigma\) is positive semidefinite with \(\Tr(\sigma) = 1\), and for every \(T > 0\),
  \[
    \sigma = \frac{\ee^{-H / T}}{\Tr(\ee^{-H / T})}.
  \]
\end{enumerate}
\end{proposition}

\subsection{Windowed density response}\label{subsec:model-resp}

For each reciprocal lattice index \(p = (p_0, p_1, p_2) \in \Lambda_\ell = (\Z/\ell\Z)^3\), let \(\theta = (\theta_0, \theta_1, \theta_2)\) be a real wave vector representing \(2\pi p / \ell \bmod 2\pi\Z^3\) (whose periodic Brillouin-zone norm is \(\abs{\theta}_{\mathrm{BZ}} = \operatorname{dist}(\theta, 2\pi\Z^3)\), attained by the unique representative in \((-\pi, \pi]^3\)), and define the additive character \(z_x(p) = \ee^{\ii \theta \cdot x}\) with real and imaginary parts \(c_x(p) = \re z_x(p)\) and \(s_x(p) = \im z_x(p)\). The nearest-neighbor one-particle dispersion above the band minimum is \(\eps_p = \sum_{j=0}^2 2(1 - \cos\theta_j)\); for \(g > 0\), the energy scale and Bogoliubov-type frequency cutoff are
\begin{equation}\label{eq:scales-def}
  \eps_p = \sum_{j=0}^2 2\bigl(1 - \cos\theta_j\bigr),
  \qquad
  h = \eps_p + 10 g\rho,
  \qquad
  \Omega = 4\sqrt{\eps_p h}.
\end{equation}
For any real site potential \(f : \Lambda_\ell \to \R\), define the diagonal density operator \(D_f = \sum_{x \in \Lambda_\ell} f_x n_x\) on \(\cF_{\ell, N}\), and write \(\widetilde{A} = O^{\mathsf{T}} A O\) for the matrix of \(A\) in the real eigenbasis \(O\). The complex Fourier density matrix element in the real eigenbasis is
\begin{equation}\label{eq:amp-def}
  B_{ik}(p) = (\widetilde{D}_{c(p)})_{ik} - \ii\, (\widetilde{D}_{s(p)})_{ik}
  = \braket{i}{B_p}{k},
  \qquad
  B_p = \sum_{x \in \Lambda_\ell} \ee^{-\ii\theta \cdot x} n_x.
\end{equation}
Write \(d_{ik} = E_k - E_i\) for energy differences and define the two-orientation transition intensity
\begin{equation}\label{eq:int-def}
  I_{ik}(p) = \abs{B_{ik}(p)}^2 + \abs{B_{ki}(p)}^2,
\end{equation}
which counts both matrix-element orientations even when \(p\) is self-inverse (\(-p = p\) in \(\Lambda_\ell\)). For any cutoff \(\omega \in \R\) and \(N \ge 1\), the per-particle windowed static density susceptibility and positive-frequency dynamic structure factor are
\begin{align}
  \chi_{\le\omega}(p)
    &= \frac{1}{N} \sum_{\substack{i, k \in \cF_{\ell, N}\\ 0 < d_{ik} \le \omega}}
       \frac{w_i - w_k}{d_{ik}}\, I_{ik}(p), \label{eq:chi-def}\\
  S^+_{\le\omega}(p)
    &= \frac{1}{N} \sum_{\substack{i, k \in \cF_{\ell, N}\\ 0 < d_{ik} \le \omega}}
       w_i\, I_{ik}(p), \label{eq:S-def}
\end{align}
with both quantities understood to vanish if \(\omega \le 0\) (empty sum) or in the vacuum sector \(N = 0\). All equal-energy pairs (\(E_k = E_i\)) are strictly excluded by the condition \(0 < d_{ik}\), while transitions at the upper endpoint \(d_{ik} = \omega\) are included.

More generally, for any complex unitary matrix \(U\) on \(\C^{\cF_{\ell, N}}\) diagonalizing \(H\) with real eigenvalue tuple \(E' : \cF_{\ell, N} \to \R\) (in arbitrary order), define the transformed density matrix \(C(p, U) = U^\dagger B_p U\) and, for any real kernel \(b(a_1, a_2, d)\) and \(N \ge 1\), the single-orientation windowed sum
\begin{equation}\label{eq:chan-def}
  \mathcal{C}_{T, \omega}(E', U; b)
  = \frac{1}{N} \sum_{\substack{i, k \in \cF_{\ell, N}\\ 0 < E'_k - E'_i \le \omega}}
    b\bigl(w_i(E', T), w_k(E', T), E'_k - E'_i\bigr)\,
    \abs{C_{ik}(p, U)}^2.
\end{equation}
Taking \(b_{\chi}(a_1, a_2, d) = (a_1 - a_2)/d\) and \(b_S(a_1, a_2, d) = a_1\) gives the single-orientation susceptibility and positive-frequency structure factor in the eigenbasis \(U\).

\begin{proposition}[Fourier density spectral identities]\label{prop:spectral}
Fix \(\ell \ge 3\), \(N \in \Nat\), \(g, T \in \R\), and \(p \in \Lambda_\ell\).
\begin{enumerate}
  \item \emph{Dispersion and matrix elements.} One has \(\eps_p = \sum_{j=0}^2 2(1 - \cos(2\pi p_j/\ell))\), with \(\eps_p > 0\) whenever \(p \ne 0\). For all \(i, k \in \cF_{\ell, N}\), \(B_{ik}(p) = \sum_{m \in \cF_{\ell, N}} O_{mi} \bigl(\sum_x \overline{z_x(p)}\, n_x(m)\bigr) O_{mk}\) and \(I_{ik}(p) = 2\abs{B_{ik}(p)}^2\). If \(-p = p\), then \(\im B_{ik}(p) = 0\) and \(I_{ik}(p) = 2(\re B_{ik}(p))^2\).
  \item \emph{Lattice \(f\)-sum rule and fluctuation--dissipation inequality.} With \(w_i = w_i(E, T)\),
  \begin{equation}\label{eq:fsum-prop}
    \sum_{i, k :\, d_{ik} > 0} (w_i - w_k)\, d_{ik}\, I_{ik}(p)
    = \sum_{j=0}^2 2\bigl(1 - \cos\theta_j\bigr)\, \langle D_j \rangle
    \le 2 N \eps_p.
  \end{equation}
  Moreover, for every \(T > 0\) and every \(\omega \in \R\),
  \begin{equation}\label{eq:fdt-prop}
    T\, \chi_{\le\omega}(p) \le S^+_{\le\omega}(p).
  \end{equation}
  \item \emph{Complex eigenbasis invariance.} Let \(U\) be any complex unitary matrix and \(E' : \cF_{\ell, N} \to \R\) any real function satisfying \(U^\dagger H U = \diag(E')\). Then for every real function \(f : \R^4 \to \R\) (without continuity or diagonal restrictions),
  \begin{equation}\label{eq:basis-inv}
    \begin{aligned}
      &\sum_{i, k} f\bigl(E'_i, E'_k, w_i(E', T), w_k(E', T)\bigr)\, \abs{C_{ik}(p, U)}^2 \\
      &\qquad = \sum_{i, k} f\bigl(E_i, E_k, w_i(E, T), w_k(E, T)\bigr)\, \abs{B_{ik}(p)}^2.
    \end{aligned}
  \end{equation}
\end{enumerate}
\end{proposition}

\subsection{Theorem statements}\label{subsec:main-thms}

Before specializing to the weak-coupling Bose--Einstein condensed wedge, a general one-body variational bound holds at \emph{every} positive coupling, particle number, temperature, and cutoff.

\begin{theorem}[All-coupling one-body variational bound]\label{thm:general}
Let \(\ell \ge 3\), \(N \ge 1\), \(g > 0\), \(T \ge 0\), \(p \in \Lambda_\ell \setminus \{0\}\), and \(\omega > 0\). Define the normalized momentum-mode occupation contrast
\begin{equation}\label{eq:contrast-def}
  a = \frac{1}{V N} \sum_{x, y \in \Lambda_\ell} \bigl(1 - \cos(\theta \cdot (x - y))\bigr)\, \gamma_{xy}.
\end{equation}
Then \(a > 0\) and
\begin{equation}\label{eq:general-bound}
  \chi_{\le\omega}(p)
  \ge \frac{a^2}{a(\eps_p + 2 g \rho') + 4 g \rho'} - \frac{2\eps_p}{\omega^2}.
\end{equation}
\end{theorem}

Theorem~\ref{thm:general} makes no small-coupling assumption and depends only on the one-body density matrix through \(a = (\bar{n}_0 - \bar{n}_p)/N\) (where \(\bar{n}_p = V^{-1}\sum_{x, y} \cos(\theta \cdot (x - y)) \gamma_{xy}\) is the mean momentum occupation), though its right-hand side can become negative when \(\omega\) is too small or when \(a\) shrinks at strong coupling. Inside the weak-coupling parameter wedge~\eqref{eq:intro-wedge}, the canonical condensation bound \(q_0 \ge 83/100\) and a direct interacting pair-contact bound produce uniform, volume-independent, all-momentum lower bounds.

\begin{theorem}[Uniform Bogoliubov-window density response]\label{thm:uniform}
Fix any integer side length \(\ell \ge 3\), particle number \(N \ge 1\) with \(\rho = N/V \le 2\), coupling \(0 < g \le 2^{-26}\), and temperature \(0 \le T \le 2^{-18} g\rho\).
\begin{enumerate}
  \item \emph{Pair contact and condensate fraction.} The interacting canonical state satisfies
  \begin{equation}\label{eq:contact-order}
    2 V \langle W \rangle \le (1 + 8 g)(N - 1) N,
    \qquad
    q_0 \ge \frac{83}{100}.
  \end{equation}
  \item \emph{Sharpened two-orientation bounds.} For every nonzero momentum \(p \in \Lambda_\ell \setminus \{0\}\), with \(h = \eps_p + 10 g\rho\) and \(\Omega = 4\sqrt{\eps_p h}\),
  \begin{align}
    \chi_{\le\Omega}(p) &\ge \frac{239}{200 h} \ge \frac{3}{10 h}
      && (T \ge 0), \label{eq:sharp-chi}\\
    S^+_{\le\Omega}(p) &\ge \frac{239 T}{200 h} \ge \frac{3 T}{10 h}
      && (T > 0). \label{eq:sharp-S}
  \end{align}
  \item \emph{Single-orientation bounds in any complex eigenbasis.} For every nonzero momentum \(p \in \Lambda_\ell \setminus \{0\}\) and every complex unitary diagonalization \(U^\dagger H U = \diag(E')\),
  \begin{align}
    \mathcal{C}_{T, \Omega}(E', U; b_\chi) &\ge \frac{239}{400 h}
      && (T \ge 0), \label{eq:single-chi}\\
    \mathcal{C}_{T, \Omega}(E', U; b_S) &\ge \frac{239 T}{400 h}
      && (T > 0). \label{eq:single-S}
  \end{align}
\end{enumerate}
\end{theorem}

Varying the frequency cutoff \(\omega > 0\) yields a sharper continuous window dependence and, at zero temperature, forces a density-active excitation with energy at most a tighter Bogoliubov ceiling.

\begin{theorem}[Arbitrary-cutoff spectral bounds]\label{thm:window}
Under the hypotheses of Theorem~\ref{thm:uniform} and for every \(p \in \Lambda_\ell \setminus \{0\}\):
\begin{enumerate}
  \item \emph{Arbitrary cutoff.} For every \(\omega > 0\),
  \begin{equation}\label{eq:arb-window}
    \chi_{\le\omega}(p)
    \ge \frac{(33/50)^2}{(33/100)\eps_p + (3 + 4g) g \rho'} - \frac{2\eps_p}{\omega^2}.
  \end{equation}
  Whenever \(\omega \ge \sqrt{2\eps_p h}\),
  \begin{equation}\label{eq:narrow-window}
    \chi_{\le\omega}(p) > \frac{8}{25 h}
    \qquad\text{and}\qquad
    \bigl(T > 0 \implies S^+_{\le\omega}(p) > \frac{8 T}{25 h}\bigr).
  \end{equation}
  \item \emph{Zero-temperature density-active excitation.} At \(T = 0\), there exist \(i, k \in \cF_{\ell, N}\) such that \(i\) minimizes \(E\) (the unique ground state),
  \begin{equation}\label{eq:gs-exc}
    0 < E_k - E_i \le \sqrt{\frac{50}{33}\, \eps_p h},
    \qquad\text{and}\qquad
    \abs{B_{ik}(p)}^2 > 0.
  \end{equation}
\end{enumerate}
\end{theorem}

Because Theorems~\ref{thm:uniform} and~\ref{thm:window} hold for every integer side length \(\ell \ge 3\) with no parity condition, sending \(\ell \to \infty\) at fixed coupling, fixed target density, and fixed temperature gives explicit shrinking-window infrared bounds and concrete unit-filling thermal bounds.

\begin{theorem}[Infrared thermodynamic scaling]\label{thm:infrared}
Fix \(0 < g \le 2^{-26}\) and a target density \(0 < r \le 2\), and set \(N_\ell = \lceil r \ell^3 \rceil\) for each integer \(\ell \ge 3\).
\begin{enumerate}
  \item \emph{Shrinking-window lower bounds at fixed temperature.} Fix \(0 \le T \le g r / 2^{18}\), and let \((p_\ell)_{\ell \ge 3}\) be any sequence of nonzero indices \(p_\ell \in \Lambda_\ell \setminus \{0\}\) with \(\eps(p_\ell) \to 0\) as \(\ell \to \infty\). Writing \(\rho_\ell = N_\ell/\ell^3\) and \(\Omega_\ell = 4\sqrt{\eps(p_\ell)(\eps(p_\ell) + 10 g \rho_\ell)}\), we have \(\rho_\ell \to r\), \(\Omega_\ell \to 0\), and for every real constant
  \begin{equation}\label{eq:ir-const}
    c < \frac{(33/50)^2}{(3 + 4g) g r} - \frac{1}{80 g r},
  \end{equation}
  there exists \(\ell_0\) such that for all \(\ell \ge \ell_0\),
  \begin{equation}\label{eq:ir-bounds}
    \chi_{\le\Omega_\ell}(p_\ell) > c
    \qquad\text{and}\qquad
    \bigl(T > 0 \implies S^+_{\le\Omega_\ell}(p_\ell) > T c\bigr).
  \end{equation}
  \item \emph{Vanishing excitation energies at fundamental wave vectors.} For any sequence of coordinate axes \(j_\ell \in \{0, 1, 2\}\) and fundamental momenta \(p_\ell = e_{j_\ell}\), one has \(p_\ell \ne 0\) and \(\eps(p_\ell) \to 0\). At \(T = 0\), for every \(\delta > 0\), for all sufficiently large \(\ell\) there exist \(i, k \in \cF_{\ell, N_\ell}\) such that \(i\) is the unique ground state, \(0 < E_k - E_i < \delta\), and \(\abs{B_{ik}(p_\ell)}^2 > 0\).
  \item \emph{Exact unit filling at fixed positive temperature.} For every integer \(\ell \ge 3\) and every axis \(j \in \{0, 1, 2\}\), setting \(N = \ell^3\), \(p = e_j\), \(T = g/2^{18}\), and \(s = 2\pi/\ell\), one has \(\rho = 1\), \(p \ne 0\), \(T > 0\),
  \begin{equation}\label{eq:unit-fill}
    0 < \Omega \le 4\abs{s}\sqrt{s^2 + 10 g},
    \qquad\text{and}\qquad
    S^+_{\le\Omega}(e_j) \ge \frac{239 T}{200 h}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{remark}[Scope of the bounds]\label{rem:scope}
Theorems~\ref{thm:general}--\ref{thm:infrared} localize substantial density-response spectral weight inside the Bogoliubov window \((0, \Omega(p)]\) and guarantee at least one density-active excitation at or below \(\sqrt{(50/33)\eps_p h}\) at zero temperature, but they do not assert the following stronger properties:
\begin{enumerate}
  \item We do not isolate a single sharp quasiparticle pole, prove a positive lower bound on excitation energies, determine or prove uniqueness of the sound velocity, or prove that a nonzero-frequency peak persists without broadening.
  \item Theorem~\ref{thm:infrared}(1) establishes eventual strict lower bounds at fixed \((g, r, T)\) without claiming that \(\chi_{\le\Omega_\ell}(p_\ell)\) or \(S^+_{\le\Omega_\ell}(p_\ell)\) converges to a unique thermodynamic limit.
  \item Zero temperature is treated directly at finite volume via~\eqref{eq:prob-def}, and no exchange is performed among the thermodynamic limit \(\ell \to \infty\), the zero-temperature limit \(T \downarrow 0\), the weak-coupling limit \(g \downarrow 0\), and the zero-frequency limit \(\omega \downarrow 0\) at fixed momentum.
\end{enumerate}
\end{remark}

\section{Finite-Cutoff Spectral Inequalities}\label{sec:spectral}

In this section we prove Proposition~\ref{prop:spectral}(1)--(2), derive the finite-cutoff spectral variational inequality relating \(\chi_{\le\omega}(p)\) to double commutators, and evaluate both the lattice density \(f\)-sum rule and the momentum-mode occupation contrast.

\subsection{Finite-cutoff inverse-energy splitting}\label{subsec:spectral-dual}

Fix \(\ell \ge 3\), \(N \in \Nat\), and \(g, T \in \R\). For any real matrix \(C\) on \(\cF_{\ell, N}\), write \([X, Y] = X Y - Y X\) and define the double-commutator moment
\begin{equation}\label{eq:Q-def}
  Q(C) = \bigl\langle [C^{\mathsf{T}}, [H, C]] \bigr\rangle.
\end{equation}
In the real orthonormal eigenbasis \(O\) of \(H\) with eigenvalues \(E_i\) and canonical weights \(w_i = w_i(E, T)\), rotating operators via \(\widetilde{A} = O^{\mathsf{T}} A O\) satisfies \(\widetilde{A^{\mathsf{T}}} = \widetilde{A}^{\mathsf{T}}\), \(\widetilde{[H, C]}_{ik} = (E_i - E_k)\widetilde{C}_{ik}\), and
\begin{equation}\label{eq:comm-spectral}
  \bigl\langle [D, A] \bigr\rangle
  = \sum_{i, k} (w_i - w_k)\, \widetilde{D}_{ik}\, \widetilde{A}_{ki}
\end{equation}
for all real matrices \(D, A\). Setting \(D = C^{\mathsf{T}}\) and \(A = [H, C]\) in~\eqref{eq:comm-spectral} yields the spectral representation
\begin{equation}\label{eq:Q-spectral}
  Q(C) = \sum_{i, k} (w_i - w_k)(E_k - E_i)\, \widetilde{C}_{ik}^2.
\end{equation}
For every \(T \ge 0\), \(w_i(E, T)\) is nonincreasing in \(E_i\) (at \(T = 0\), \(w_i > 0\) only at the minimum energy; at \(T > 0\), \(\ee^{-E_i/T}\) decreases strictly in \(E_i\)), so every summand in~\eqref{eq:Q-spectral} is nonnegative and \(Q(C) \ge 0\). Moreover, \(E_i = E_k\) implies \(w_i = w_k\) for all \(T \in \R\).

Define the symmetric inverse-energy weight \(\lambda_{ik}\), the first-moment weight \(\mu_{ik}\), and the windowed weight \(\lambda_{ik}^\omega\) for \(\omega > 0\) by
\begin{equation}\label{eq:weights-def}
  \lambda_{ik} =
  \begin{cases}
    \dfrac{w_i - w_k}{E_k - E_i}, & E_k \ne E_i,\\[6pt]
    0, & E_k = E_i,
  \end{cases}
  \qquad
  \mu_{ik} = (w_i - w_k)(E_k - E_i),
  \qquad
  \lambda_{ik}^\omega = \ind_{0 < E_k - E_i \le \omega}\, \lambda_{ik}.
\end{equation}
Then \(\lambda_{ik} = \lambda_{ki}\), \(\mu_{ik} = \mu_{ki} = \lambda_{ik}(E_k - E_i)^2\), and \(\lambda_{ik}(E_k - E_i) = w_i - w_k\) for all pairs \((i, k)\) and all \(T \in \R\) (including \(E_i = E_k\)); whenever \(T \ge 0\), both \(\lambda_{ik} \ge 0\) and \(\mu_{ik} \ge 0\) hold as well.

\begin{lemma}[Pointwise finite-cutoff splitting]\label{lem:cut-pair}
For every \(T \ge 0\), every \(\omega > 0\), and every pair \(i, k \in \cF_{\ell, N}\),
\begin{equation}\label{eq:cut-pair}
  \lambda_{ik} \le \lambda_{ik}^\omega + \lambda_{ki}^\omega + \frac{\mu_{ik}}{\omega^2}.
\end{equation}
\end{lemma}

\begin{proof}
By symmetry in \((i, k)\), assume \(E_i \le E_k\). If \(E_i = E_k\), then \(\lambda_{ik} = 0\) while the right-hand side is nonnegative. If \(0 < E_k - E_i \le \omega\), then \(\lambda_{ik}^\omega = \lambda_{ik}\), while \(\lambda_{ki}^\omega \ge 0\) and \(\mu_{ik}/\omega^2 \ge 0\). If \(E_k - E_i > \omega\), then \((E_k - E_i)^2 \ge \omega^2\) and \(\lambda_{ik} \ge 0\), so \(\lambda_{ik} \le \lambda_{ik}(E_k - E_i)^2/\omega^2 = \mu_{ik}/\omega^2 \le \lambda_{ik}^\omega + \lambda_{ki}^\omega + \mu_{ik}/\omega^2\).
\end{proof}

\begin{proposition}[Finite-cutoff spectral variational inequality]\label{prop:dual}
Let \(\ell \ge 3\), \(N \ge 1\), \(g \in \R\), \(T \ge 0\), \(\omega > 0\), and \(p \in \Lambda_\ell\). Writing \(D_c = D_{c(p)}\) and \(D_s = D_{s(p)}\), for every pair of real matrices \(A_c, A_s\) on \(\cF_{\ell, N}\) and every real scalar \(r \in \R\),
\begin{equation}\label{eq:density-dual}
  2 r \bigl(\langle [D_c, A_c] \rangle + \langle [D_s, A_s] \rangle\bigr)
  \le N \chi_{\le\omega}(p)
      + \frac{Q(D_c) + Q(D_s)}{\omega^2}
      + r^2 \bigl(Q(A_c) + Q(A_s)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
For any real matrices \(D, A\) and any \(i, k \in \cF_{\ell, N}\), write \(b = \widetilde{D}_{ik}\) and \(a = \widetilde{A}_{ki}\). Since \(\lambda_{ik} \ge 0\), expanding \(\lambda_{ik}(b - r(E_k - E_i)a)^2 \ge 0\) and using \(\lambda_{ik}(E_k - E_i) = w_i - w_k\) and \(\lambda_{ik}(E_k - E_i)^2 = \mu_{ik} = \mu_{ki}\) gives
\[
  2 r (w_i - w_k) b a \le \lambda_{ik} b^2 + r^2 \mu_{ki} a^2.
\]
Bounding \(\lambda_{ik} b^2\) by Lemma~\ref{lem:cut-pair} yields
\[
  2 r (w_i - w_k) \widetilde{D}_{ik} \widetilde{A}_{ki}
  \le \bigl(\lambda_{ik}^\omega + \lambda_{ki}^\omega\bigr) \widetilde{D}_{ik}^2
      + \frac{\mu_{ik} \widetilde{D}_{ik}^2}{\omega^2}
      + r^2 \mu_{ki} \widetilde{A}_{ki}^2.
\]
Summing over all \(i, k \in \cF_{\ell, N}\) and exchanging indices in the \(\lambda_{ki}^\omega\) and \(\mu_{ki}\) sums gives
\begin{equation}\label{eq:single-dual}
  2 r \langle [D, A] \rangle
  \le \sum_{i, k} \lambda_{ik}^\omega \bigl(\widetilde{D}_{ik}^2 + \widetilde{D}_{ki}^2\bigr)
      + \frac{Q(D)}{\omega^2}
      + r^2 Q(A).
\end{equation}
Now apply~\eqref{eq:single-dual} to \((D_c, A_c)\) and \((D_s, A_s)\) and add the two inequalities. By~\eqref{eq:amp-def} and~\eqref{eq:int-def},
\[
  \abs{B_{ik}(p)}^2 = (\widetilde{D}_c)_{ik}^2 + (\widetilde{D}_s)_{ik}^2,
  \qquad
  I_{ik}(p) = (\widetilde{D}_c)_{ik}^2 + (\widetilde{D}_c)_{ki}^2
              + (\widetilde{D}_s)_{ik}^2 + (\widetilde{D}_s)_{ki}^2,
\]
so the sum of the two windowed terms equals \(N\chi_{\le\omega}(p)\), establishing~\eqref{eq:density-dual}.
\end{proof}

Notice that~\eqref{eq:density-dual} requires no assumption that \(Q(A_c) + Q(A_s) > 0\); the real trial parameter \(r\) remains completely free until the optimization step in Section~\ref{sec:bounds}.

\subsection{Detailed-balance transfer to positive frequencies}\label{subsec:fdt}

At strictly positive temperature \(T > 0\), every upward transition satisfies the elementary fluctuation--dissipation inequality.

\begin{proof}[Proof of~\eqref{eq:fdt-prop} in Proposition~\ref{prop:spectral}(2)]
Fix \(T > 0\) and any pair \((i, k)\) with \(d_{ik} = E_k - E_i > 0\). By~\eqref{eq:prob-def}, \(w_k = w_i \ee^{-d_{ik}/T}\). Applying the convexity bound \(1 - d_{ik}/T \le \ee^{-d_{ik}/T}\) multiplied by \(w_i \ge 0\) gives \(w_i - w_i d_{ik}/T \le w_k\), and rearranging yields
\begin{equation}\label{eq:detailed-balance}
  T\, \frac{w_i - w_k}{d_{ik}} \le w_i.
\end{equation}
Multiplying~\eqref{eq:detailed-balance} by \(I_{ik}(p) \ge 0\), summing over all pairs satisfying \(0 < d_{ik} \le \omega\), and dividing by \(N\) (with both sides equal to \(0\) when \(N = 0\)) yields \(T \chi_{\le\omega}(p) \le S^+_{\le\omega}(p)\) for every \(\omega \in \R\).
\end{proof}

\subsection{Lattice \(f\)-sum rule}\label{subsec:fsum}

We now verify the additive-character identities on \(\Lambda_\ell = (\Z/\ell\Z)^3\), prove Proposition~\ref{prop:spectral}(1) and~\eqref{eq:fsum-prop}, and bound the momentum-mode occupation contrast.

Recall \(z_x(p) = \ee^{\ii\theta \cdot x}\) with \(\theta_j = 2\pi p_j/\ell\), \(c_x(p) = \re z_x(p)\), \(s_x(p) = \im z_x(p)\), and define the unit-circle kernel
\begin{equation}\label{eq:kernel-def}
  K_{xy}(p) = c_x(p) c_y(p) + s_x(p) s_y(p) = \re\bigl(z_x(p)\overline{z_y(p)}\bigr) = \cos\bigl(\theta \cdot (x - y)\bigr).
\end{equation}
For all \(x, y \in \Lambda_\ell\), \(c_x(p)^2 + s_x(p)^2 = 1\), \(K_{xx}(p) = 1\), \(-1 \le K_{xy}(p) \le 1\), and for each axis \(j \in \{0, 1, 2\}\),
\begin{equation}\label{eq:edge-cost}
  \bigl(c_x(p) - c_{x + e_j}(p)\bigr)^2 + \bigl(s_x(p) - s_{x + e_j}(p)\bigr)^2
  = 2\bigl(1 - \cos\theta_j\bigr) \ge 0.
\end{equation}
If \(p \ne 0\), then some coordinate \(p_j \ne 0\) in \(\Z/\ell\Z\), so \(z_{e_j}(p) \ne 1\). Translation invariance of the sum \(\sum_x z_x(p)\) under \(x \mapsto x + e_j\) gives \((z_{e_j}(p) - 1)\sum_x z_x(p) = 0\), hence \(\sum_x z_x(p) = 0\) and \(\sum_y K_{xy}(p) = 0\) for every \(x \in \Lambda_\ell\). Simultaneously, \(z_{e_j}(p) \ne 1 = z_0(p)\) implies that the \(j\)-th term in~\eqref{eq:edge-cost} is strictly positive, so \(\eps_p > 0\) whenever \(p \ne 0\).

Because \(D_f = \sum_x f_x n_x\) is diagonal in the real occupation basis and \(O\) is real orthogonal, \(\widetilde{D}_f\) is real symmetric: \((\widetilde{D}_f)_{ki} = (\widetilde{D}_f)_{ik}\). Hence \(B_{ki}(p) = B_{ik}(p)\) and \(I_{ik}(p) = 2\abs{B_{ik}(p)}^2\). Moreover, \(B_{ik}(-p) = \overline{B_{ik}(p)}\), so if \(-p = p\) then \(B_{ik}(p)\) is real and \(I_{ik}(p) = 2(\re B_{ik}(p))^2\). This proves Proposition~\ref{prop:spectral}(1). For zero-temperature discussions of the nearest-neighbor lattice energy-weighted density sum rule in optical-lattice Bose--Hubbard models, see also~\cite{rb2004,huber2007}.

\begin{lemma}[Exact lattice \(f\)-sum rule]\label{lem:fsum}
For every \(\ell \ge 3\), \(N \in \Nat\), \(g, T \in \R\), and \(p \in \Lambda_\ell\),
\begin{equation}\label{eq:fsum-lem}
  \sum_{i, k :\, d_{ik} > 0} (w_i - w_k)\, d_{ik}\, I_{ik}(p)
  = Q(D_c) + Q(D_s)
  = \sum_{j=0}^2 2\bigl(1 - \cos\theta_j\bigr)\, \langle D_j \rangle
  \le 2 N \eps_p.
\end{equation}
\end{lemma}

\begin{proof}
Since \(D_f = \sum_x f_x b_x^\dagger b_x\) and \([b_z^\dagger b_z, b_x^\dagger b_y] = (\delta_{zx} - \delta_{zy}) b_x^\dagger b_y\), we have
\[
  [D_f, b_x^\dagger b_y] = (f_x - f_y) b_x^\dagger b_y,
  \qquad
  \bigl[D_f, [D_f, b_x^\dagger b_y]\bigr] = (f_x - f_y)^2 b_x^\dagger b_y.
\]
Because \(D_f\) and \(W\) are both diagonal in the occupation basis, \([D_f, W] = 0\). Using \(D_f^{\mathsf{T}} = D_f\) and \(H = g W - \sum_j D_j\),
\[
  [D_f, [H, D_f]]
  = \sum_{j=0}^2 [D_f, [D_f, D_j]]
  = \sum_{j=0}^2 \sum_{x \in \Lambda_\ell}
    (f_x - f_{x + e_j})^2 \bigl(b_x^\dagger b_{x + e_j} + b_{x + e_j}^\dagger b_x\bigr).
\]
Taking the expectation, summing over \(f \in \{c(p), s(p)\}\), and substituting~\eqref{eq:edge-cost} gives the middle equality in~\eqref{eq:fsum-lem}:
\[
  Q(D_c) + Q(D_s) = \sum_{j=0}^2 2\bigl(1 - \cos\theta_j\bigr)\, \langle D_j \rangle.
\]
To equate \(Q(D_c) + Q(D_s)\) with the upward spectral sum on the left of~\eqref{eq:fsum-lem}, observe that for any function \(\Phi_{ik}\) vanishing whenever \(E_i = E_k\), splitting all pairs \((i, k)\) according to \(E_i < E_k\), \(E_i = E_k\), and \(E_i > E_k\) gives
\[
  \sum_{i, k :\, d_{ik} > 0} (\Phi_{ik} + \Phi_{ki}) = \sum_{i, k} \Phi_{ik}.
\]
Applying this to \(\Phi_{ik} = \mu_{ik} \abs{B_{ik}(p)}^2\) (which vanishes when \(E_i = E_k\) and satisfies \(\mu_{ik} = \mu_{ki}\)) and using~\eqref{eq:Q-spectral} yields the first equality in~\eqref{eq:fsum-lem}. Finally, the one-body Cauchy--Schwarz bound \(\gamma_{xy} \le \rho\) (from \(\langle (b_x - b_y)^\dagger (b_x - b_y)\rangle \ge 0\) and translation invariance \(\gamma_{xx} = \rho\)) implies \(\langle D_j \rangle = 2 V \gamma_{0, e_j} \le 2 V \rho = 2N\) for each axis \(j\), whence the inequality in~\eqref{eq:fsum-lem} follows since \(2(1 - \cos\theta_j) \ge 0\).
\end{proof}

Next, for any real site potential \(f : \Lambda_\ell \to \R\), define the unnormalized one-particle transfer operator
\begin{equation}\label{eq:gain-def}
  G_f = \sum_{x \in \Lambda_\ell} \sum_{i \in \Lambda_\ell} f_x\, b_x^\dagger b_i,
\end{equation}
and the unnormalized occupation imbalance
\begin{equation}\label{eq:imbalance-def}
  \mathcal{I}(p) = \sum_{x, y \in \Lambda_\ell} \bigl(1 - K_{xy}(p)\bigr)\, \gamma_{xy}.
\end{equation}
When \(N \ge 1\), writing \(\bar{n}_p = V^{-1}\sum_{x, y} K_{xy}(p)\gamma_{xy}\) for the mean occupation of momentum \(p\) (so \(\bar{n}_0 = N q_0\)), the normalized occupation contrast in Theorem~\ref{thm:general} is \(a = m = \mathcal{I}(p)/(VN) = (\bar{n}_0 - \bar{n}_p)/N\).

\begin{lemma}[Momentum-mode occupation contrast]\label{lem:contrast}
Let \(\ell \ge 3\), \(N \in \Nat\), \(g, T \in \R\), and \(p \in \Lambda_\ell\).
\begin{enumerate}
  \item \(\langle [D_c, G_c] \rangle + \langle [D_s, G_s] \rangle = \mathcal{I}(p)\) (which equals \(V N m\) whenever \(N \ge 1\)).
  \item If \(N \ge 1\) and \(p \ne 0\), then \(2 q_0 - 1 \le m \le 1\).
  \item If \(N \ge 1\), \(T \ge 0\), and \(p \ne 0\), then \(m > 0\).
\end{enumerate}
\end{lemma}

\begin{proof}
Using \([D_f, b_x^\dagger b_y] = (f_x - f_y) b_x^\dagger b_y\),
\[
  \langle [D_f, G_f] \rangle = \sum_{x, y \in \Lambda_\ell} f_x(f_x - f_y)\, \gamma_{xy}.
\]
Summing over \(f \in \{c(p), s(p)\}\) and using \(c_x^2 + s_x^2 = 1\) and \(c_x c_y + s_x s_y = K_{xy}(p)\) gives part~(1).

For part~(2), the canonical one-body density matrix satisfies the translation-invariant Gram bounds \((2 q_0 - 1)\rho \le \gamma_{xy} \le \rho\) for all \(x, y \in \Lambda_\ell\) (from the nonnegativity of the squared norms of \(b_x + b_y - 2 b_{k=0}/\sqrt{V}\) and \(b_x - b_y\)). Because \(p \ne 0\) implies \(\sum_y K_{xy}(p) = 0\) and \(1 - K_{xy}(p) \ge 0\), summing \((1 - K_{xy}(p))\) against \((2 q_0 - 1)\rho \le \gamma_{xy} \le \rho\) produces
\[
  V N (2 q_0 - 1) = \sum_{x, y} \bigl(1 - K_{xy}(p)\bigr)(2 q_0 - 1)\rho
  \le \mathcal{I}(p)
  \le \sum_{x, y} \bigl(1 - K_{xy}(p)\bigr)\rho = V N,
\]
giving \(2 q_0 - 1 \le m \le 1\).

For part~(3), the off-diagonal entries of \(-H\) in the occupation basis are nonnegative and form a connected graph on \(\cF_{\ell, N}\). By the Perron--Frobenius theorem at \(T = 0\) and the heat-kernel expansion of \(\ee^{-H/T}\) at \(T > 0\), every entry \(\sigma_{mn}\) of the canonical density matrix is strictly positive for all \(g \in \R\) and \(T \ge 0\). Since \(b_x^\dagger b_y\) has nonnegative entries with a strictly positive transition \((v \uplus \{y\}) \to (v \uplus \{x\})\) for any \(v \in \cF_{\ell, N-1}\), we have \(\gamma_{xy} > 0\) for all \(x, y\). Because \(\sum_y (1 - K_{0y}(p)) = V > 0\), at least one term \((1 - K_{0y}(p))\gamma_{0y}\) is strictly positive while all terms are nonnegative, so \(\mathcal{I}(p) > 0\) and \(m > 0\).
\end{proof}

\section{Four-Point Contact Control}\label{sec:contact}

To insert an explicit trial operator into Proposition~\ref{prop:dual}, we must control its double-commutator moment \(Q(A_f) = Q_0(A_f) + g\, Q_W(A_f)\), where
\begin{equation}\label{eq:Q-split}
  Q_0(C) = \bigl\langle [C^{\mathsf{T}}, [H_0, C]] \bigr\rangle,
  \qquad
  Q_W(C) = \bigl\langle [C^{\mathsf{T}}, [W, C]] \bigr\rangle.
\end{equation}
Here \(Q_W(C)\) need not have a definite sign at nonzero momentum. In this section we show that antisymmetrizing the one-particle transfer operator halves the kinetic cost \(Q_0\) while preserving the mixed commutator, prove a direct interacting pair-contact bound inside the canonical \(N\)-particle sector, and reduce the six-term four-point expansion of \(Q_W\) to three controlled quantities.

\subsection{Halving the kinetic cost by antisymmetrization}\label{subsec:anti-kin}

For any real site function \(f : \Lambda_\ell \to \R\), recall the unnormalized transfer operator \(G_f = \sum_{x, i} f_x b_x^\dagger b_i\) from~\eqref{eq:gain-def}. Define its antisymmetrization and normalized trial operator
\begin{equation}\label{eq:anti-def}
  F_f = G_f - G_f^{\mathsf{T}} = \sum_{x, i \in \Lambda_\ell} (f_x - f_i)\, b_x^\dagger b_i,
  \qquad
  A_f = \frac{1}{2 V} F_f.
\end{equation}

\begin{lemma}[Kinetic eigenoperator identity]\label{lem:kinetic-gain}
Fix \(\ell \ge 3\), \(N \in \Nat\), \(g, T \in \R\), and \(p \in \Lambda_\ell\).
\begin{enumerate}
  \item For every real function \(f : \Lambda_\ell \to \R\),
  \begin{equation}\label{eq:gain-bracket}
    \bigl\langle [G_f^{\mathsf{T}}, G_f] \bigr\rangle
    = V\, \bigl\langle [D_f, G_f] \bigr\rangle.
  \end{equation}
  \item For both real components \(f \in \{c(p), s(p)\}\),
  \begin{equation}\label{eq:kinetic-parts}
    [H_0, G_f] = \eps_p\, G_f,
  \end{equation}
  while for the constant function \(f \equiv 1\), \([H_0, G_1] = 0\).
\end{enumerate}
\end{lemma}

\begin{proof}
For any \(i, y \in \Lambda_\ell\), the elementary commutator \([b_i^\dagger b_y, b_x^\dagger b_j] = \delta_{yx} b_i^\dagger b_j - \delta_{ij} b_x^\dagger b_y\) gives
\[
  [b_i^\dagger b_y, G_f]
  = f_y \sum_{j \in \Lambda_\ell} b_i^\dagger b_j
    - \sum_{x \in \Lambda_\ell} f_x b_x^\dagger b_y.
\]
Multiplying by \(f_y\), taking the canonical expectation, and using \(G_f^{\mathsf{T}} = \sum_{y, i} f_y b_i^\dagger b_y\), symmetry \(\gamma_{xy} = \gamma_{yx}\), and translation invariance of the row sum \(\sum_j \gamma_{ij} = \sum_j \gamma_{yj}\) gives
\[
  \bigl\langle [G_f^{\mathsf{T}}, G_f] \bigr\rangle
  = \sum_{y, i \in \Lambda_\ell} f_y \sum_{x \in \Lambda_\ell} (f_y - f_x)\, \gamma_{yx}
  = V \sum_{y, x \in \Lambda_\ell} f_y(f_y - f_x)\, \gamma_{yx}
  = V\, \bigl\langle [D_f, G_f] \bigr\rangle,
\]
proving~\eqref{eq:gain-bracket}.

For part~(2), let \(S_a = \sum_x b_x^\dagger b_{x + a}\) for any shift \(a \in \Lambda_\ell\). Then \(S_a^{\mathsf{T}} = S_{-a}\), and the commutator formula above yields
\[
  [S_a, G_f] = G_{f(\cdot + a)} - G_f.
\]
Hence \([D_j, G_f] = [S_{e_j} + S_{-e_j}, G_f] = G_{f(\cdot + e_j) + f(\cdot - e_j) - 2 f}\). For both \(f = c(p)\) and \(f = s(p)\), the trigonometric shift identity
\[
  f(x + e_j) + f(x - e_j) = 2\cos\theta_j\, f(x) = \bigl(2 - 2(1 - \cos\theta_j)\bigr) f(x)
\]
gives \([D_j, G_f] = -2(1 - \cos\theta_j) G_f\), and summing over \(j \in \{0, 1, 2\}\) with \(H_0 = -\sum_j D_j\) yields~\eqref{eq:kinetic-parts}. When \(f \equiv 1\), \(f(x + e_j) + f(x - e_j) - 2 f(x) = 0\), so \([H_0, G_1] = 0\).
\end{proof}

\begin{proposition}[Antisymmetrized transfer moments]\label{prop:anti-kin}
Under the assumptions of Lemma~\ref{lem:kinetic-gain} with \(N \ge 1\), the antisymmetrized operators \(F_f = G_f - G_f^{\mathsf{T}}\) and \(A_f = F_f / (2V)\) satisfy:
\begin{enumerate}
  \item For every real site function \(f : \Lambda_\ell \to \R\), \(\langle [D_f, F_f/2] \rangle = \langle [D_f, G_f] \rangle\). In particular,
  \begin{equation}\label{eq:anti-mixed}
    \frac{1}{N} \bigl(\langle [D_c, A_c] \rangle + \langle [D_s, A_s] \rangle\bigr) = m.
  \end{equation}
  \item For any real matrix \(A\) satisfying \([H_0, A] = e A\),
  \begin{equation}\label{eq:anti-kinetic-alg}
    \bigl[(A - A^{\mathsf{T}})^{\mathsf{T}}, [H_0, A - A^{\mathsf{T}}]\bigr]
    = 2 e\, [A^{\mathsf{T}}, A].
  \end{equation}
  Consequently, for both \(f \in \{c(p), s(p)\}\),
  \begin{equation}\label{eq:anti-moment-split}
    Q(F_f) = 2 \eps_p V\, \langle [D_f, G_f] \rangle + g\, Q_W(F_f),
  \end{equation}
  and therefore
  \begin{equation}\label{eq:probe-kin}
    \frac{1}{N} \bigl(Q_0(A_c) + Q_0(A_s)\bigr) = \frac{\eps_p m}{2}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Because \(\sigma^{\mathsf{T}} = \sigma\) and \(D_f^{\mathsf{T}} = D_f\), taking the transpose inside the trace gives
\[
  \langle [D_f, G_f^{\mathsf{T}}] \rangle
  = \langle [D_f, G_f^{\mathsf{T}}]^{\mathsf{T}} \rangle
  = \langle [G_f, D_f] \rangle
  = -\langle [D_f, G_f] \rangle,
\]
so \(\langle [D_f, F_f/2] \rangle = \langle [D_f, G_f] \rangle\), and summing over \(f \in \{c(p), s(p)\}\) with Lemma~\ref{lem:contrast}(1) gives~\eqref{eq:anti-mixed}.

For~\eqref{eq:anti-kinetic-alg}, since \(H_0^{\mathsf{T}} = H_0\), transposing \([H_0, A] = e A\) yields \([H_0, A^{\mathsf{T}}] = -e A^{\mathsf{T}}\). Hence \([H_0, A - A^{\mathsf{T}}] = e(A + A^{\mathsf{T}})\), and
\[
  \bigl[(A - A^{\mathsf{T}})^{\mathsf{T}}, [H_0, A - A^{\mathsf{T}}]\bigr]
  = e\, [A^{\mathsf{T}} - A, A + A^{\mathsf{T}}]
  = 2 e\, [A^{\mathsf{T}}, A].
\]
Applying~\eqref{eq:anti-kinetic-alg} to \(A = G_f\) with \(e = \eps_p\) (Lemma~\ref{lem:kinetic-gain}(2)) and taking the expectation via~\eqref{eq:gain-bracket} yields~\eqref{eq:anti-moment-split}. Dividing by \(4 V^2 N\) (since \(A_f = F_f / (2V)\)) and summing over \(f \in \{c(p), s(p)\}\) gives~\eqref{eq:probe-kin}.
\end{proof}

Comparing~\eqref{eq:probe-kin} against the un-antisymmetrized choice \(G_f / V\) makes the role of antisymmetrization transparent: using \(G_f / V\) directly yields \(N^{-1}\sum_f Q_0(G_f / V) = \eps_p m\), twice the kinetic cost of~\eqref{eq:probe-kin}.

\subsection{Canonical pair-contact bound}\label{subsec:pair-contact}

For particle number \(N = n + 1 \ge 1\) (so the intermediate sector has \(n \ge 0\) particles, including the vacuum \(n = 0\) when \(N = 1\)), define the four-point correlation function on \(\cF_{\ell, N}\) by
\begin{equation}\label{eq:four-def}
  t_{abcd} = \bigl\langle a_a^{\mathsf{T}} (b_b^\dagger b_c)_{\cF_{\ell, n}} a_d \bigr\rangle
  = \bigl\langle b_a^\dagger b_b^\dagger b_c b_d \bigr\rangle,
  \qquad a, b, c, d \in \Lambda_\ell.
\end{equation}
When \(N = 1\), the intermediate hopping operator on \(\cF_{\ell, 0}\) vanishes identically, so \(t_{abcd} = 0\). Writing \(M = N(N - 1)\), we record four elementary identities valid for all \(g, T \in \R\) (and \(T \ge 0\) for positivity):
\begin{enumerate}
  \item \emph{Reversal symmetry and entrywise nonnegativity:} \(t_{abcd} = t_{dcba}\) (by \(\sigma^{\mathsf{T}} = \sigma\)), and for every \(T \ge 0\), \(t_{abcd} \ge 0\) (since \(\sigma_{mn} > 0\) while \(a_a\) and \(b_b^\dagger b_c\) have nonnegative entries).
  \item \emph{Contraction and total mass:} Because \(\sum_x (b_x^\dagger b_x)_{\cF_{\ell, n}} = n \Id\) and \(a_a^{\mathsf{T}} a_d = (b_a^\dagger b_d)_{\cF_{\ell, N}}\),
  \begin{equation}\label{eq:four-contract}
    \sum_{x \in \Lambda_\ell} t_{axxd} = (N - 1)\, \gamma_{ad},
    \qquad
    \sum_{i, j \in \Lambda_\ell} t_{ijji} = N(N - 1) = M.
  \end{equation}
  \item \emph{Diagonal pair-contact identity:} Because \(a_x^{\mathsf{T}} (b_x^\dagger b_x)_{\cF_{\ell, n}} a_x = n_x(n_x - 1)\),
  \begin{equation}\label{eq:contact-id}
    \sum_{x \in \Lambda_\ell} t_{xxxx} = 2 \langle W \rangle.
  \end{equation}
  \item \emph{Gram positivity and weighted Cauchy--Young inequality:} For any fixed site \(x\) and real function \(f : \Lambda_\ell \to \R\), setting \(C = \sum_i f_i a_i\) yields
  \begin{equation}\label{eq:four-gram}
    \sum_{i, j \in \Lambda_\ell} f_i f_j\, t_{jxxi}
    = \bigl\langle C^{\mathsf{T}} (b_x^\dagger b_x)_{\cF_{\ell, n}} C \bigr\rangle \ge 0.
  \end{equation}
  Likewise, for every \(x, i, j \in \Lambda_\ell\) and every \(d \in \R\), when \(N \ge 2\) (say \(N = n' + 2\)), nonnegativity of \(\langle (d\, a_x a_x - 2\, a_j a_i)^{\mathsf{T}} (d\, a_x a_x - 2\, a_j a_i) \rangle \ge 0\) (and trivially \(0 \le 0\) when \(N = 1\)) yields
  \begin{equation}\label{eq:four-young}
    4 d\, t_{xxji} \le d^2\, t_{xxxx} + 4\, t_{ijji}.
  \end{equation}
\end{enumerate}

The proof of Theorem~\ref{thm:uniform} uses two quantitative weak-coupling estimates from~\cite{misaki2026bhbec} across the parameter wedge~\eqref{eq:intro-wedge} (in addition to the general equilibrium and one-body Gram properties of Section~\ref{sec:spectral}):
\begin{enumerate}
  \item[(I)] \emph{Canonical condensation:} \(q_0 \ge 83/100\) throughout~\eqref{eq:intro-wedge}.
  \item[(II)] \emph{Canonical energy upper bound:} Defining the uniform trial energy \(E_{\mathrm{tr}} = g M / (2V)\) and error scale \(\mathcal{E} = g^2 \rho N\), throughout~\eqref{eq:intro-wedge} the canonical energy obeys
  \begin{equation}\label{eq:weak-energy}
    \langle H \rangle + 6 N \le \frac{g M}{2 V} + 2 g^2 \rho N.
  \end{equation}
  At \(T = 0\),~\eqref{eq:weak-energy} follows immediately from the normalized constant wavefunction on the labeled configuration space \(\Lambda_\ell^N\), whose occupation-basis vector \(V^{-N/2} B_{\ell, N}^{\mathsf{T}} \mathbf{1}\) has amplitudes \(\psi_{\mathrm{tr}}(m) = \sqrt{c(m)/V^N}\) and satisfies \(\langle H \rangle + 6N \le E_{\mathrm{tr}} < E_{\mathrm{tr}} + 2\mathcal{E}\); at \(T > 0\), the healing length \(h_{\mathrm{heal}} = (g\rho)^{-1/2} \ge 5000\) satisfies \(\beta = T^{-1} \ge 2^{18} h_{\mathrm{heal}}^2 \ge h_{\mathrm{heal}}^2\), so the thermal Neumann-cube energy bound yields~\eqref{eq:weak-energy}.
\end{enumerate}

\begin{proposition}[Canonical pair-contact bound]\label{prop:weak-contact}
Under the hypotheses of Theorem~\ref{thm:uniform} (\(\ell \ge 3\), \(N \ge 1\), \(\rho \le 2\), \(0 < g \le 2^{-26}\), \(0 \le T \le 2^{-18} g\rho\)),
\begin{equation}\label{eq:weak-contact}
  2 V \langle W \rangle
  = V \sum_{x \in \Lambda_\ell} t_{xxxx}
  \le (1 + 8 g) N(N - 1) = (1 + 8 g) M.
\end{equation}
\end{proposition}

\begin{proof}
If \(N = 1\), both sides equal \(0\) because \(n_x(n_x - 1) = 0\) on \(\cF_{\ell, 1}\). Assume \(N \ge 2\). By Lemma~\ref{lem:fsum}'s bound \(\langle D_j \rangle \le 2N\) for each \(j \in \{0, 1, 2\}\), the kinetic energy satisfies \(\langle H_0 \rangle = -\sum_{j=0}^2 \langle D_j \rangle \ge -6N\), i.e., \(\langle H_0 \rangle + 6N \ge 0\). Combining this with~\eqref{eq:weak-energy} and~\eqref{eq:contact-id} gives
\[
  g \sum_{x \in \Lambda_\ell} t_{xxxx}
  = 2 g \langle W \rangle
  \le 2\bigl(\langle H \rangle + 6 N\bigr)
  \le \frac{g M}{V} + 4 g^2 \rho N.
\]
Dividing by \(g > 0\) and multiplying by \(V > 0\) yields \(V \sum_x t_{xxxx} \le M + 4 g N^2\). Since \(N \ge 2\) implies \(N \le 2(N - 1)\) and hence \(N^2 \le 2 M\), we obtain \(V \sum_x t_{xxxx} \le (1 + 8 g) M\).
\end{proof}

This proves Theorem~\ref{thm:uniform}(1) without invoking free-gas particle statistics or differentiating a thermodynamic limit with respect to \(g\).

\subsection{Contraction of the interaction commutator}\label{subsec:skew-contact}

Write \(e_{xi} = b_x^\dagger b_i\) on \(\cF_{\ell, N}\) (\(N = n + 1 \ge 1\)) and define the elementary four-site interaction double commutator
\begin{equation}\label{eq:entry-def}
  \mathcal{E}_{xy, ij} = \bigl\langle [e_{jy}, [W, e_{xi}]] \bigr\rangle.
\end{equation}

\begin{lemma}[Six-term interaction commutator expansion]\label{lem:entry-eq}
For every \(N \ge 1\), \(g, T \in \R\), and \(x, y, i, j \in \Lambda_\ell\),
\begin{equation}\label{eq:entry-eq}
  \begin{aligned}
    \mathcal{E}_{xy, ij}
    ={}& 2\delta_{xy}\, t_{jxxi} + 2\delta_{ij}\, t_{xiiy} \\
       & - \delta_{xj}\, t_{xxyi} - \delta_{iy}\, t_{xjii} \\
       & - \delta_{ij}\, t_{xxxy} - \delta_{xy}\, t_{jiii}.
  \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Because \(W(m \uplus \{x\}) = W(m) + n_x(m)\) on \(\cF_{\ell, n}\), the rectangular annihilation operator satisfies \(a_x W_{\cF_{\ell, N}} - W_{\cF_{\ell, n}} a_x = (b_x^\dagger b_x)_{\cF_{\ell, n}} a_x\). Substituting \(e_{xi} = a_x^{\mathsf{T}} a_i\) yields
\[
  [W, e_{xi}] = \bigl((b_x^\dagger b_x)_{\cF_{\ell, n}} a_x\bigr)^{\mathsf{T}} a_i
              - a_x^{\mathsf{T}} \bigl((b_i^\dagger b_i)_{\cF_{\ell, n}} a_i\bigr).
\]
Writing \(e_N = (e_{jy})_{\cF_{\ell, N}}\) and \(e_n = (e_{jy})_{\cF_{\ell, n}}\), the rectangular intertwining identities
\[
  a_z e_N - e_n a_z = \delta_{zj}\, a_y,
  \qquad
  (b_z^\dagger b_z a_z) e_N - e_n (b_z^\dagger b_z a_z)
  = 2\delta_{zj}\, b_z^\dagger b_z a_y - \delta_{zy}\, b_j^\dagger b_z a_z
\]
together with the rectangular Leibniz identity
\[
  [e_N, X^{\mathsf{T}} Y]
  = (e_N X^{\mathsf{T}} - X^{\mathsf{T}} e_n) Y + X^{\mathsf{T}} (e_n Y - Y e_N)
\]
for matrices \(X, Y : \R^{\cF_{\ell, N}} \to \R^{\cF_{\ell, n}}\), followed by taking the canonical expectation, expand \(\mathcal{E}_{xy, ij}\) directly into the six four-point terms in~\eqref{eq:entry-eq}.
\end{proof}

Now define the vertex Gram kernel associated with the unit-circle vectors \(u_x = (c_x(p), s_x(p)) \in S^1\):
\begin{equation}\label{eq:D-def}
  D_{xij}
  = (u_x - u_i) \cdot (u_x - u_j)
  = 1 - K_{xi}(p) - K_{xj}(p) + K_{ij}(p),
\end{equation}
and set
\begin{equation}\label{eq:PRJ-def}
  P = \sum_{x, i, j} D_{xij}\, t_{jxxi},
  \qquad
  R = \sum_{x, i, j} D_{xij}\, t_{xxji},
  \qquad
  J = \sum_{x, y, i} D_{ixy}\, t_{xxxy}.
\end{equation}

\begin{lemma}[Exact contraction of the antisymmetric contact moment]\label{lem:anti-id}
For every \(\ell \ge 3\), \(N \ge 1\), \(g, T \in \R\), and \(p \in \Lambda_\ell\),
\begin{equation}\label{eq:anti-id}
  Q_W(F_c) + Q_W(F_s) = 4 P + 2 R - 2 J.
\end{equation}
\end{lemma}

\begin{proof}
Since \(F_f = \sum_{x, i} (f_x - f_i) e_{xi}\) and \(F_f^{\mathsf{T}} = \sum_{y, j} (f_y - f_j) e_{jy}\), summing over \(f \in \{c(p), s(p)\}\) gives
\[
  Q_W(F_c) + Q_W(F_s)
  = \sum_{x, y, i, j} W_{xy, ij}\, \mathcal{E}_{xy, ij},
\]
where \(W_{xy, ij} = (u_x - u_i) \cdot (u_y - u_j) = K_{xy} - K_{xj} - K_{iy} + K_{ij}\). On the four diagonal faces selected by the Kronecker deltas in~\eqref{eq:entry-eq}, the identity \(K_{zz} = 1\) gives
\[
  W_{xx, ij} = D_{xij},
  \qquad
  W_{xy, ii} = D_{ixy},
  \qquad
  W_{xy, ix} = -D_{xiy},
  \qquad
  W_{xy, yj} = -D_{yxj}.
\]
Substituting Lemma~\ref{lem:entry-eq} separates the six contractions into three pairs:
\begin{itemize}
  \item The first two terms give \(2 \sum_{x,i,j} D_{xij} t_{jxxi} + 2 \sum_{x,y,i} D_{ixy} t_{xiiy} = 4 P\) upon applying \(t_{xiiy} = t_{yiix}\) and relabeling \((i, y, x) \mapsto (x, j, i)\).
  \item The middle two terms carry two minus signs (one from~\eqref{eq:entry-eq} and one from \(W_{xy, ix} = -D_{xiy}\) and \(W_{xy, yj} = -D_{yxj}\)), yielding \(+\sum_{x,y,i} D_{xiy} t_{xxyi} + \sum_{x,y,j} D_{yxj} t_{xjyy} = +2 R\) after applying \(t_{xjyy} = t_{yyjx}\) and relabeling.
  \item The last two terms give \(-\sum_{x,y,i} D_{ixy} t_{xxxy} - \sum_{x,i,j} D_{xij} t_{jiii} = -2 J\) upon applying \(t_{jiii} = t_{iiij}\) and relabeling.
\end{itemize}
Combining the three pairs yields~\eqref{eq:anti-id}.
\end{proof}

\begin{proposition}[Antisymmetric double-commutator upper bound]\label{prop:probe-bound}
Under the hypotheses of Theorem~\ref{thm:uniform} and for every \(p \in \Lambda_\ell \setminus \{0\}\), the three quantities in~\eqref{eq:PRJ-def} satisfy
\begin{equation}\label{eq:PRJ-bounds}
  J \ge 0,
  \qquad
  P \le 2 V M,
  \qquad
  R \le (2 + 8 g) V M.
\end{equation}
Consequently, \(Q_W(F_c) + Q_W(F_s) \le (12 + 16 g) V M\), and the normalized trial operators \(A_f = F_f / (2V)\) obey
\begin{equation}\label{eq:probe-bound}
  \frac{1}{N} \bigl(Q(A_c) + Q(A_s)\bigr)
  \le \frac{\eps_p m}{2} + (3 + 4 g) g \rho'.
\end{equation}
\end{proposition}

\begin{proof}
We establish the three bounds in~\eqref{eq:PRJ-bounds} separately:
\begin{enumerate}
  \item \emph{Lower bound \(J \ge 0\).} Summing \(D_{ixy} = 1 - K_{ix} - K_{iy} + K_{xy}\) over \(i \in \Lambda_\ell\) first and using \(\sum_i K_{ix} = \sum_i K_{iy} = 0\) (since \(p \ne 0\)) yields \(\sum_i D_{ixy} = V(1 + K_{xy}) \ge 0\). Because \(t_{xxxy} \ge 0\) for all \(T \ge 0\), it follows that \(J = \sum_{x, y} V(1 + K_{xy}) t_{xxxy} \ge 0\) without needing pointwise positivity of \(D_{ixy}\).
  \item \emph{Upper bound \(P \le 2 V M\).} For each fixed \(x \in \Lambda_\ell\), adding the complementary inner product \((u_x + u_i) \cdot (u_x + u_j)\) cancels the linear terms in \(u_x\):
  \[
    D_{xij} + (u_x + u_i) \cdot (u_x + u_j)
    = (u_x - u_i) \cdot (u_x - u_j) + (u_x + u_i) \cdot (u_x + u_j)
    = 2\bigl(1 + K_{ij}(p)\bigr).
  \]
  By Gram positivity~\eqref{eq:four-gram} applied separately to the cosine and sine coordinates of \(u_x + u_i\), we have \(\sum_{i, j} [(u_x + u_i) \cdot (u_x + u_j)] t_{jxxi} \ge 0\), so
  \[
    P \le 2 \sum_{i, j} \bigl(1 + K_{ij}(p)\bigr) \sum_{x \in \Lambda_\ell} t_{jxxi}
      = 2 (N - 1) \sum_{i, j} \bigl(1 + K_{ij}(p)\bigr) \gamma_{ji}
  \]
  by~\eqref{eq:four-contract}. On the other hand, adding \(\sum_{i, j} (1 + K_{ij}) \gamma_{ji}\) to \(\mathcal{I}(p) = \sum_{i, j} (1 - K_{ij}) \gamma_{ji}\) gives \(2 \sum_{i, j} \gamma_{ji} = 2 V N q_0\). Since \(\mathcal{I}(p) \ge V N (2 q_0 - 1)\) by Lemma~\ref{lem:contrast}(2), we obtain \(\sum_{i, j} (1 + K_{ij})\gamma_{ji} \le V N\), and therefore \(P \le 2 (N - 1) V N = 2 V M\).
  \item \emph{Upper bound \(R \le (2 + 8 g) V M\).} By Cauchy--Schwarz in \(\R^2\) on \(D_{xij} = (u_x - u_i) \cdot (u_x - u_j)\) and \(\norm{u_x - u_y}^2 = 2(1 - K_{xy})\),
  \[
    D_{xij}^2 \le 2\bigl(1 - K_{xi}(p)\bigr) \cdot 2\bigl(1 - K_{xj}(p)\bigr).
  \]
  Summing over \(i, j \in \Lambda_\ell\) and using \(\sum_i (1 - K_{xi}) = V\) gives
  \begin{equation}\label{eq:D-sq-mass}
    \sum_{i, j \in \Lambda_\ell} D_{xij}^2
    \le \Biggl(\sum_{i \in \Lambda_\ell} 2\bigl(1 - K_{xi}(p)\bigr)\Biggr)^2
    = 4 V^2
  \end{equation}
  for every site \(x \in \Lambda_\ell\). Applying the weighted Cauchy--Young inequality~\eqref{eq:four-young} with \(d = D_{xij}\) to each triple \((x, i, j)\) and summing over \(i, j\) via~\eqref{eq:D-sq-mass} and~\eqref{eq:four-contract} gives
  \[
    4 \sum_{i, j} D_{xij}\, t_{xxji}
    \le 4 V^2 t_{xxxx} + 4 M.
  \]
  Summing over \(x \in \Lambda_\ell\), dividing by \(4\), and applying Proposition~\ref{prop:weak-contact} yields
  \[
    R \le V^2 \sum_{x \in \Lambda_\ell} t_{xxxx} + V M
      \le (1 + 8 g) V M + V M
      = (2 + 8 g) V M.
  \]
\end{enumerate}
Inserting~\eqref{eq:PRJ-bounds} into Lemma~\ref{lem:anti-id} gives
\[
  Q_W(F_c) + Q_W(F_s) \le 4(2 V M) + 2(2 + 8 g) V M = (12 + 16 g) V M.
\]
Dividing by \(4 V^2 N\) (using \(M/(VN) = (N - 1)/V = \rho'\)) and combining with Proposition~\ref{prop:anti-kin}(2) establishes~\eqref{eq:probe-bound}.
\end{proof}

\subsection{All-coupling comparison at zero momentum}\label{subsec:all-coupling}

Outside the weak-coupling wedge (for arbitrary \(N \ge 1\), \(g > 0\), \(T \ge 0\), and \(p \ne 0\)), we do not have Proposition~\ref{prop:weak-contact}, yet a clean one-body upper bound on \(Q(G_c/V) + Q(G_s/V)\) still follows by comparing against the constant transfer \(G_1\).

\begin{proposition}[All-coupling transfer moment bound]\label{prop:transfer-all}
For every \(\ell \ge 3\), \(N \ge 1\), \(g > 0\), \(T \ge 0\), and \(p \in \Lambda_\ell \setminus \{0\}\),
\begin{equation}\label{eq:transfer-all}
  \frac{1}{N} \bigl(Q(G_c / V) + Q(G_s / V)\bigr)
  \le m(\eps_p + 2 g \rho') + 4 g \rho'.
\end{equation}
\end{proposition}

\begin{proof}
Because \([H_0, G_1] = 0\) (Lemma~\ref{lem:kinetic-gain}(2)), \(Q(G_1) = g\, Q_W(G_1)\). Since \(Q(G_1) \ge 0\) for all \(T \ge 0\) and \(g > 0\), we deduce \(Q_W(G_1) \ge 0\).

For any real function \(f\), expanding \(Q_W(G_f) = \sum_{x, y} f_x f_y \mathcal{K}_{xy}\) where \(\mathcal{K}_{xy} = \sum_{i, j} \mathcal{E}_{xy, ij}\), dropping the four nonpositive terms in Lemma~\ref{lem:entry-eq} (valid since \(t_{abcd} \ge 0\) for \(T \ge 0\)), and contracting via~\eqref{eq:four-contract} gives
\[
  \mathcal{K}_{xy} \le 2\delta_{xy} L_x + 2(N - 1)\gamma_{xy},
  \qquad
  L_x = \sum_{i, j} t_{jxxi}.
\]
Because the kernel \(K_{xy}(p)\) changes sign, we cannot multiply \(\mathcal{K}_{xy}\) by \(K_{xy}(p)\) directly; instead, adding \(Q_W(G_1) = \sum_{x, y} \mathcal{K}_{xy}\) converts the weight into the nonnegative quantity \(1 + K_{xy}(p) \ge 0\):
\[
  Q_W(G_c) + Q_W(G_s) + Q_W(G_1)
  = \sum_{x, y} \bigl(1 + K_{xy}(p)\bigr)\, \mathcal{K}_{xy}
  \le 4 \sum_x L_x + 2(N - 1) \sum_{x, y} \bigl(1 + K_{xy}(p)\bigr)\gamma_{xy}.
\]
By~\eqref{eq:four-contract}, \(\sum_x L_x = (N - 1)\sum_{i, j} \gamma_{ji} = (N - 1) V N q_0\), while \(\sum_{x, y}(1 + K_{xy})\gamma_{xy} = 2 V N q_0 - \mathcal{I}(p)\). Using \(Q_W(G_1) \ge 0\) and \(\mathcal{I}(p) \ge V N (2 q_0 - 1)\) (Lemma~\ref{lem:contrast}(2)) eliminates \(q_0\):
\[
  Q_W(G_c) + Q_W(G_s)
  \le (N - 1)\bigl(8 V N q_0 - 2 \mathcal{I}(p)\bigr)
  \le (N - 1)\bigl(4 V N + 2 \mathcal{I}(p)\bigr).
\]
Combining this with the kinetic part \(Q_0(G_c) + Q_0(G_s) = \eps_p V \mathcal{I}(p)\) (from Lemma~\ref{lem:kinetic-gain}) and dividing by \(V^2 N\) yields~\eqref{eq:transfer-all}.
\end{proof}

\needspace{11\baselineskip}
\section{Spectral Bounds in the Bogoliubov Window}\label{sec:bounds}

We now assemble the estimates of Sections~\ref{sec:spectral} and~\ref{sec:contact} to prove Theorems~\ref{thm:general}--\ref{thm:infrared} and Proposition~\ref{prop:spectral}(3).

\subsection{Monotone variational optimization}\label{subsec:optimize}

A key feature of the variational step is that only a \emph{lower bound} \(m \ge a > 0\) on the occupation contrast is required: choosing the trial amplitude \(r\) from \(a\) rather than the exact unknown value \(m\) preserves monotonicity in \(m\).

\begin{lemma}[Monotone quadratic optimization]\label{lem:optimize}
Let \(a > 0\), \(k > 0\), \(u \ge 0\), \(\omega > 0\), \(e \in \R\), \(m \ge a\), and \(\chi \in \R\). Suppose that for every real scalar \(r \in \R\),
\begin{equation}\label{eq:opt-hyp}
  2 r m \le \chi + \frac{2 e}{\omega^2} + r^2(k m + u).
\end{equation}
Then
\begin{equation}\label{eq:opt-conc}
  \chi \ge \frac{a^2}{a k + u} - \frac{2 e}{\omega^2}.
\end{equation}
\end{lemma}

\begin{proof}
Set \(D = a k + u > 0\) and substitute \(r = a / D\) into~\eqref{eq:opt-hyp}:
\[
  \chi + \frac{2 e}{\omega^2}
  \ge (2 r - k r^2) m - u r^2
  = \frac{a(a k + 2 u)}{D^2}\, m - \frac{a^2 u}{D^2}.
\]
Because \(a(a k + 2 u) \ge 0\) and \(m \ge a\), replacing \(m\) by \(a\) gives
\[
  \chi + \frac{2 e}{\omega^2}
  \ge \frac{a^2(a k + 2 u) - a^2 u}{D^2}
  = \frac{a^2(a k + u)}{D^2}
  = \frac{a^2}{D},
\]
which rearranges to~\eqref{eq:opt-conc}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (8.60,5.85);

  \fill[bandfill]
    (1.609,0.950) -- (1.651,1.073) -- (1.883,1.656) -- (2.014,1.930) --
    (2.115,2.119) -- (2.346,2.492) -- (2.578,2.796) -- (2.810,3.048) --
    (3.041,3.260) -- (3.273,3.438) -- (3.504,3.590) -- (3.736,3.721) --
    (3.968,3.835) -- (4.199,3.934) -- (4.431,4.020) -- (4.663,4.097) --
    (4.894,4.165) -- (5.126,4.225) -- (5.357,4.279) -- (5.589,4.328) --
    (5.821,4.371) -- (6.052,4.411) -- (6.284,4.447) -- (6.515,4.479) --
    (6.747,4.509) -- (6.979,4.537) -- (7.210,4.562) -- (7.442,4.585) --
    (7.674,4.606) -- (7.718,4.610) -- (7.905,4.625) -- (8.137,4.644) --
    (8.368,4.660) -- (8.600,4.676) --
    (8.600,0.950) -- cycle;

  \draw[bandink!70,densely dotted,line width=0.75pt] (1.10,4.993) -- (8.60,4.993);
  \draw[midgray,dash dot,line width=0.70pt] (1.10,1.869) -- (8.60,1.869);

  \draw[midgray,densely dotted,line width=0.60pt] (2.014,0.950) -- (2.014,1.930);
  \draw[bandink!60,densely dotted,line width=0.65pt] (7.718,0.950) -- (7.718,4.610);

  \draw[warmink,densely dashed,line width=1.15pt]
    (1.483,0.950) -- (1.541,1.143) -- (1.776,1.809) -- (2.012,2.330) --
    (2.014,2.334) -- (2.247,2.746) -- (2.482,3.082) -- (2.718,3.358) --
    (2.953,3.588) -- (3.188,3.780) -- (3.424,3.944) -- (3.659,4.084) --
    (3.894,4.205) -- (4.129,4.309) -- (4.365,4.401) -- (4.600,4.481) --
    (4.835,4.552) -- (5.071,4.615) -- (5.306,4.672) -- (5.541,4.722) --
    (5.776,4.768) -- (6.012,4.808) -- (6.247,4.845) -- (6.482,4.879) --
    (6.718,4.910) -- (6.953,4.938) -- (7.188,4.964) -- (7.424,4.987) --
    (7.659,5.009) -- (7.718,5.014) -- (7.894,5.029) -- (8.129,5.047) --
    (8.365,5.064) -- (8.600,5.080);

  \draw[bandink,line width=1.40pt]
    (1.609,0.950) -- (1.651,1.073) -- (1.883,1.656) -- (2.014,1.930) --
    (2.115,2.119) -- (2.346,2.492) -- (2.578,2.796) -- (2.810,3.048) --
    (3.041,3.260) -- (3.273,3.438) -- (3.504,3.590) -- (3.736,3.721) --
    (3.968,3.835) -- (4.199,3.934) -- (4.431,4.020) -- (4.663,4.097) --
    (4.894,4.165) -- (5.126,4.225) -- (5.357,4.279) -- (5.589,4.328) --
    (5.821,4.371) -- (6.052,4.411) -- (6.284,4.447) -- (6.515,4.479) --
    (6.747,4.509) -- (6.979,4.537) -- (7.210,4.562) -- (7.442,4.585) --
    (7.674,4.606) -- (7.718,4.610) -- (7.905,4.625) -- (8.137,4.644) --
    (8.368,4.660) -- (8.600,4.676);

  \draw[warmink,fill=white,line width=0.85pt] (2.014,1.930) ++(-1.9pt,-1.9pt) rectangle ++(3.8pt,3.8pt);
  \fill[bandink] (7.718,4.610) circle (2.2pt);
  \draw[warmink,fill=white,line width=0.85pt] (7.718,5.014) circle (2.0pt);

  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=warmink]
    at (2.15,2.08) {\(\bigl(\sqrt{2},\,\tfrac{8}{25}\bigr)\)};
  \node[anchor=north east,font=\fontsize{6.5pt}{7.5pt}\selectfont\bfseries,text=bandink]
    at (7.64,4.46) {\(\bigl(4,\,\tfrac{239}{200}\bigr)\)};
  \node[anchor=south east,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=warmink]
    at (7.64,5.12) {\(\tfrac{1327}{1000}\)};
  \node[anchor=south west,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=bandink]
    at (2.35,5.02) {asymptote \(\tfrac{33}{25}\)};
  \node[anchor=north east,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=subgray]
    at (8.50,1.84) {baseline \(\tfrac{3}{10}\)};
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=slateink]
    at (2.05,1.22) {\(\sqrt{\tfrac{50}{33}}\) (bound zero)};
  \draw[slateink,->,line width=0.55pt] (2.02,1.22) -- (1.69,1.01);

  \draw[bandink,line width=1.40pt] (3.55,3.15) -- (4.03,3.15);
  \fill[bandink] (3.79,3.15) circle (1.6pt);
  \node[anchor=west,font=\scriptsize] at (4.10,3.15) {Uniform \(L(r) = \tfrac{33}{25} - \tfrac{2}{r^2}\)};

  \draw[warmink,densely dashed,line width=1.15pt] (3.55,2.68) -- (4.03,2.68);
  \draw[warmink,fill=white,line width=0.8pt] (3.79,2.68) circle (1.6pt);
  \node[anchor=west,font=\scriptsize] at (4.10,2.68) {Iterated IR \(\tfrac{363}{250} - \tfrac{2}{r^2}\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.20,5.76) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (8.60,5.85);
\fill[slateink] (1.609,0.950) ++(0,2.3pt) -- ++(2.3pt,-2.3pt) -- ++(-2.3pt,-2.3pt) -- ++(-2.3pt,2.3pt) -- cycle;

\foreach \rv/\rl in {1.0/1, 2.0/2, 3.0/3, 4.0/4} {
  \pgfmathsetmacro{\tx}{1.10+(\rv-1.0)/3.4*7.50}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.85) -- (\tx,5.72);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\rl\)};
}
\foreach \rv in {1.5, 2.5, 3.5} {
  \pgfmathsetmacro{\tx}{1.10+(\rv-1.0)/3.4*7.50}
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.85) -- (\tx,5.78);
}
\node[font=\footnotesize] at (4.85,0.18) {Cutoff ratio \(r = \omega / \sqrt{\eps_p h}\)};

\foreach \yv/\yl in {0.0/0, 0.4/0.4, 0.8/0.8, 1.2/1.2, 1.6/1.6} {
  \pgfmathsetmacro{\ty}{0.95+\yv/1.60*4.90}
  \draw[black,line width=0.6pt] (1.10,\ty) -- (1.23,\ty);
  \draw[black,line width=0.6pt] (8.60,\ty) -- (8.47,\ty);
  \node[left=2pt,font=\scriptsize] at (1.10,\ty) {\(\yl\)};
}
\foreach \yv in {0.2, 0.6, 1.0, 1.4} {
  \pgfmathsetmacro{\ty}{0.95+\yv/1.60*4.90}
  \draw[black,line width=0.45pt] (1.10,\ty) -- (1.17,\ty);
  \draw[black,line width=0.45pt] (8.60,\ty) -- (8.53,\ty);
}
\node[rotate=90,font=\footnotesize] at (0.28,3.40) {Lower bound on \(h\,\chi_{\le\omega}(p)\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (9.02,5.86) {(b)};

\begin{scope}[shift={(12.15,3.45)}]
  \fill[bandfill!45] (0,0) circle (1.58);
  \draw[slateink!75,line width=0.75pt] (0,0) circle (1.58);
  \draw[midgray!60,line width=0.45pt] (-1.82,0) -- (1.82,0);
  \draw[midgray!60,line width=0.45pt] (0,-1.82) -- (0,1.82);

  \coordinate (O)  at (0,0);
  \coordinate (Ux) at (15:1.58);
  \coordinate (Ui) at (118:1.58);
  \coordinate (Uj) at (-68:1.58);
  \coordinate (Nx) at (195:1.58);

  \draw[bandink,line width=1.30pt,->] (Ui) -- (Ux);
  \draw[bandink,line width=1.30pt,->] (Uj) -- (Ux);

  \draw[warmink,densely dashed,line width=1.05pt,->] (Nx) -- (Ui);
  \draw[warmink,densely dashed,line width=1.05pt,->] (Nx) -- (Uj);

  \draw[slateink!65,densely dotted,line width=0.65pt] (Nx) -- (Ux);

  \fill[bandink] (Ux) circle (2.2pt);
  \fill[black] (Ui) circle (2.0pt);
  \fill[black] (Uj) circle (2.0pt);
  \draw[warmink,fill=white,line width=0.85pt] (Nx) circle (2.0pt);

  \node[anchor=west,font=\scriptsize\bfseries,text=bandink] at (15:1.72) {\(u_x\)};
  \node[anchor=south east,font=\scriptsize] at (118:1.70) {\(u_i\)};
  \node[anchor=north west,font=\scriptsize] at (-68:1.68) {\(u_j\)};
  \node[anchor=east,font=\scriptsize,text=warmink] at (195:1.72) {\(-u_x\)};

  \node[anchor=south west,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=bandink] at (0.64,1.34) {\(u_x - u_i\)};
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=bandink] at (1.36,-0.78) {\(u_x - u_j\)};
  \node[anchor=east,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=warmink] at (-1.38,0.68) {\(u_x + u_i\)};

  \node[anchor=north,font=\fontsize{6.5pt}{7.6pt}\selectfont,text=subgray,align=center]
    at (0,-1.96)
    {\(D_{xij} = (u_x - u_i)\cdot(u_x - u_j)\)\\[-0.5pt]
     \(D_{xij} + (u_x + u_i)\cdot(u_x + u_j) = 2(1 + K_{ij})\)};
\end{scope}
\end{tikzpicture}
\caption{Cutoff dependence of the normalized lower-bound curves and unit-circle Gram completion of the four-point contact kernel. (a) Uniform lower-bound function \(L(r) = 33/25 - 2/r^2\) satisfying \(h\,\chi_{\le\omega}(p) > L(r)\) (solid blue, shaded positive region) as a function of the cutoff ratio \(r = \omega/\sqrt{\eps_p h}\), together with the iterated infrared limit \(L_{\mathrm{IR}}(r) = 363/250 - 2/r^2\) obtained from~\eqref{eq:arb-window} by taking the infrared thermodynamic limit (\(\ell \to \infty\), \(\eps_p \to 0\)) at fixed positive coupling \(g\) and density first, and then sending \(g \downarrow 0\) (dashed crimson). Highlighted landmarks mark the zero of the uniform lower bound at \(r = \sqrt{50/33}\) (slate diamond; the true susceptibility remains strictly positive there), the narrow-window value \(L(\sqrt{2}) = 8/25\) (open crimson square), the canonical cutoff \(L(4) = 239/200\) (filled blue circle), and the iterated infrared value \(L_{\mathrm{IR}}(4) = 1327/1000\) (open crimson circle); the horizontal dash-dot line marks the baseline \(3/10\) and the dotted line marks the asymptote \(33/25\). (b) Geometric cancellation underlying the direct four-point bound \(P \le 2 V M\) in Proposition~\ref{prop:probe-bound}: on the unit circle \(S^1\), adding the positive semidefinite Gram form \((u_x + u_i)\cdot(u_x + u_j)\) (dashed chords from \(-u_x\)) to the signed vertex kernel \(D_{xij} = (u_x - u_i)\cdot(u_x - u_j)\) (solid chords to \(u_x\)) eliminates \(u_x\) and produces \(2(1 + K_{ij})\).}
\label{fig:window-gram}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
Fix \(\ell \ge 3\), \(N \ge 1\), \(g > 0\), \(T \ge 0\), \(p \ne 0\), and \(\omega > 0\). By Lemma~\ref{lem:contrast}(3), \(a = m > 0\). Inserting \(A_c = G_c / V\) and \(A_s = G_s / V\) into Proposition~\ref{prop:dual}, dividing by \(N > 0\), and applying Lemma~\ref{lem:fsum}, Lemma~\ref{lem:contrast}(1), and Proposition~\ref{prop:transfer-all} gives~\eqref{eq:opt-hyp} with \(e = \eps_p\), \(k = \eps_p + 2 g \rho' > 0\) (since \(\eps_p > 0\) and \(\rho' \ge 0\)), and \(u = 4 g \rho' \ge 0\). Applying Lemma~\ref{lem:optimize} with \(a = m\) yields~\eqref{eq:general-bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}(2) and Theorem~\ref{thm:window}(1)]
Under the hypotheses of Theorem~\ref{thm:uniform}, canonical condensation \(q_0 \ge 83/100\) and Lemma~\ref{lem:contrast}(2) yield \(m \ge 2 q_0 - 1 \ge 33/50\). Inserting \(A_c = F_c / (2V)\) and \(A_s = F_s / (2V)\) into Proposition~\ref{prop:dual}, dividing by \(N > 0\), and applying Lemma~\ref{lem:fsum}, Proposition~\ref{prop:anti-kin}(1), and Proposition~\ref{prop:probe-bound} gives~\eqref{eq:opt-hyp} with \(e = \eps_p\), \(k = \eps_p / 2 > 0\), and \(u = (3 + 4g) g \rho' \ge 0\). Applying Lemma~\ref{lem:optimize} with \(a = 33/50\) proves~\eqref{eq:arb-window}:
\begin{equation}\label{eq:opt-weak}
  \chi_{\le\omega}(p)
  \ge \frac{(33/50)^2}{(33/100)\eps_p + (3 + 4g) g \rho'} - \frac{2\eps_p}{\omega^2}.
\end{equation}
Because \(g \le 2^{-26}\) implies \(3 + 4g < 33/10\) and \(0 \le \rho' \le \rho\) with \(g\rho > 0\), we have \((3 + 4g) g \rho' < (33/10) g \rho = (33/100) \cdot 10 g\rho\), so the denominator in~\eqref{eq:opt-weak} is strictly smaller than \((33/100) h\) where \(h = \eps_p + 10 g\rho > 0\). Since \((33/50)^2 / (33/100) = 33/25\), we obtain the strict bound
\begin{equation}\label{eq:simple-bound}
  \chi_{\le\omega}(p) > \frac{33}{25 h} - \frac{2\eps_p}{\omega^2}
  \qquad (\forall\, \omega > 0).
\end{equation}
Specializing~\eqref{eq:simple-bound} to \(\omega = \Omega = 4\sqrt{\eps_p h} > 0\) (so \(2\eps_p / \Omega^2 = 1/(8h)\)) gives
\[
  \chi_{\le\Omega}(p) > \frac{33}{25 h} - \frac{1}{8 h} = \frac{239}{200 h} > \frac{3}{10 h},
\]
and multiplying by \(T > 0\) via~\eqref{eq:fdt-prop} gives \(S^+_{\le\Omega}(p) \ge 239 T/(200 h) \ge 3 T/(10 h)\), proving Theorem~\ref{thm:uniform}(2). Likewise, whenever \(\omega \ge \sqrt{2\eps_p h}\), we have \(2\eps_p/\omega^2 \le 1/h\), so~\eqref{eq:simple-bound} yields \(\chi_{\le\omega}(p) > (33/25 - 1)/h = 8/(25 h)\), and~\eqref{eq:fdt-prop} yields \(S^+_{\le\omega}(p) > 8 T/(25 h)\) for \(T > 0\), proving Theorem~\ref{thm:window}(1).
\end{proof}

Figure~\ref{fig:window-gram} displays the exact cutoff curve~\eqref{eq:simple-bound} alongside the iterated infrared limit from~\eqref{eq:arb-window} and illustrates the unit-circle Gram completion used in Proposition~\ref{prop:probe-bound}.

\subsection{Zero-temperature density-active excitations}\label{subsec:ground-exc}

\begin{proof}[Proof of Theorem~\ref{thm:window}(2)]
First observe that for any \(T \ge 0\) and \(\omega \in \R\), if \(\chi_{\le\omega}(p) > 0\), then at least one pair \((i, k)\) in the finite sum~\eqref{eq:chi-def} must satisfy \(w_i > 0\), \(0 < E_k - E_i \le \omega\), and \(\abs{B_{ik}(p)}^2 > 0\). Indeed, if \(\abs{B_{ik}(p)}^2 = 0\) for every pair with \(w_i > 0\) and \(0 < E_k - E_i \le \omega\), then every such term has \(I_{ik}(p) = 2\abs{B_{ik}(p)}^2 = 0\), while any term with \(w_i = 0\) and \(0 < E_k - E_i \le \omega\) has \((w_i - w_k)/(E_k - E_i) = -w_k/(E_k - E_i) \le 0\), forcing \(\chi_{\le\omega}(p) \le 0\), a contradiction.

Now set \(T = 0\) and choose \(\omega = \sqrt{(50/33)\eps_p h} > 0\). Substituting \(\omega^2 = (50/33)\eps_p h\) into the strict inequality~\eqref{eq:simple-bound} gives
\[
  \chi_{\le\omega}(p) > \frac{33}{25 h} - \frac{2\eps_p}{(50/33)\eps_p h} = \frac{33}{25 h} - \frac{33}{25 h} = 0.
\]
Hence there exist \(i, k \in \cF_{\ell, N}\) with \(w_i(E, 0) > 0\), \(0 < E_k - E_i \le \sqrt{(50/33)\eps_p h}\), and \(\abs{B_{ik}(p)}^2 > 0\). By~\eqref{eq:prob-def}, \(w_i(E, 0) > 0\) holds if and only if \(E_i \le E_j\) for all \(j \in \cF_{\ell, N}\), which is the unique ground state by Proposition~\ref{prop:model}(3).
\end{proof}

\needspace{10\baselineskip}
\subsection{Invariance across complex eigenbases}\label{subsec:basis}

We now prove Proposition~\ref{prop:spectral}(3) and Theorem~\ref{thm:uniform}(3) without assuming any entrywise symmetry \(C_{ik}(p, U) = C_{ki}(p, U)\) in a general complex eigenbasis.

\begin{proof}[Proof of Proposition~\ref{prop:spectral}(3) and Theorem~\ref{thm:uniform}(3)]
Let \(V_1\) and \(U\) be any two complex unitary matrices on \(\C^{\cF_{\ell, N}}\) satisfying \(V_1^\dagger H V_1 = \diag(F)\) and \(U^\dagger H U = \diag(E')\) for real eigenvalue tuples \(F, E'\). Set \(R = V_1^\dagger U\), which is unitary (\(R^\dagger R = R R^\dagger = \Id\)) and satisfies
\[
  \diag(F)\, R = R\, \diag(E').
\]
Comparing the \((i, a)\) entries gives \((F_i - E'_a) R_{ia} = 0\), so
\begin{equation}\label{eq:overlap-support}
  R_{ia} \ne 0 \implies F_i = E'_a.
\end{equation}
Because \(R\) is unitary, every row of \(R\) and every column of \(R\) has at least one nonzero entry. Consequently, for any pair \((i, a)\) with \(R_{ia} \ne 0\), \(F_i\) minimizes \(F\) if and only if \(E'_a\) minimizes \(E'\), so the Boltzmann factors~\eqref{eq:prob-def} satisfy \(\phi_i(F, T) = \phi_a(E', T)\) for every \(T \in \R\) (including \(T = 0\)). Moreover, \(\diag(\phi(F, T)) R = R \diag(\phi(E', T))\), and multiplying on the right by \(R^\dagger\) and taking the trace shows \(\sum_i \phi_i(F, T) = \sum_a \phi_a(E', T)\). Therefore
\begin{equation}\label{eq:overlap-prob}
  R_{ia} \ne 0 \implies w_i(F, T) = w_a(E', T).
\end{equation}

For any real function \(f : \R^4 \to \R\), define the entrywise reweighting map \(\mathcal{W}_F(A)_{ik} = f(F_i, F_k, w_i(F, T), w_k(F, T))\, A_{ik}\) on complex matrices \(A\), and similarly \(\mathcal{W}_{E'}\). By~\eqref{eq:overlap-support} and~\eqref{eq:overlap-prob}, whenever \(R_{ia} \ne 0\) and \(R_{kb} \ne 0\), the scalar multipliers for \((i, k)\) under \(F\) and for \((a, b)\) under \(E'\) coincide. Expanding matrix multiplication entrywise then yields the exact intertwining identity
\[
  \mathcal{W}_{E'}(R^\dagger A R) = R^\dagger \mathcal{W}_F(A) R.
\]
Using the trace identity \(\re\Tr\bigl(\mathcal{W}_{E'}(C) C^\dagger\bigr) = \sum_{a, b} f(E'_a, E'_b, w_a(E', T), w_b(E', T)) \abs{C_{ab}}^2\) and cyclicity of the trace with \(R R^\dagger = \Id\), setting \(A = V_1^\dagger B_p V_1\) (so \(R^\dagger A R = U^\dagger B_p U\)) yields
\[
\begin{aligned}
  &\sum_{a, b} f\bigl(E'_a, E'_b, w_a(E', T), w_b(E', T)\bigr)\, \abs{(U^\dagger B_p U)_{ab}}^2 \\
  &\qquad = \sum_{i, k} f\bigl(F_i, F_k, w_i(F, T), w_k(F, T)\bigr)\, \abs{(V_1^\dagger B_p V_1)_{ik}}^2.
\end{aligned}
\]
Choosing \(V_1 = O\) (the real eigenbasis, for which \(F = E\) and \((O^\dagger B_p O)_{ik} = B_{ik}(p)\)) establishes~\eqref{eq:basis-inv} in Proposition~\ref{prop:spectral}(3).

For Theorem~\ref{thm:uniform}(3), apply~\eqref{eq:basis-inv} with the piecewise cutoff weight defined on all of \(\R^4\) by
\[
  f(e_1, e_2, a_1, a_2) =
  \begin{cases}
    b(a_1, a_2, e_2 - e_1), & 0 < e_2 - e_1 \le \Omega,\\
    0, & \text{otherwise},
  \end{cases}
\]
which avoids any division at \(e_1 = e_2\). Since \(I_{ik}(p) = 2\abs{B_{ik}(p)}^2\) in the real eigenbasis (Proposition~\ref{prop:spectral}(1)), we obtain
\[
  2\, \mathcal{C}_{T, \Omega}(E', U; b_\chi) = \chi_{\le\Omega}(p),
  \qquad
  2\, \mathcal{C}_{T, \Omega}(E', U; b_S) = S^+_{\le\Omega}(p).
\]
Dividing~\eqref{eq:sharp-chi} and~\eqref{eq:sharp-S} by \(2\) yields~\eqref{eq:single-chi} and~\eqref{eq:single-S}.
\end{proof}

\subsection{Shrinking infrared windows}\label{subsec:infrared}

\begin{proof}[Proof of Theorem~\ref{thm:infrared}]
Fix \(0 < g \le 2^{-26}\) and \(0 < r \le 2\), and set \(N_\ell = \lceil r \ell^3 \rceil\) for each \(\ell \ge 3\). Then \(N_\ell \ge 1\), \(r \le \rho_\ell = N_\ell/\ell^3 \le r + \ell^{-3}\), and because \(r \ell^3 \le 2\ell^3 \in \Nat\), \(\lceil r\ell^3 \rceil \le 2\ell^3\), so \(r \le \rho_\ell \le 2\) for every \(\ell \ge 3\) and \(\rho_\ell \to r\) as \(\ell \to \infty\).

For part~(1), fix \(0 \le T \le g r / 2^{18}\) and any sequence \(p_\ell \in \Lambda_\ell \setminus \{0\}\) with \(\eps(p_\ell) \to 0\). Since \(\rho_\ell \ge r\), the upper temperature endpoint \(T \le g\rho_\ell / 2^{18}\) remains satisfied for every \(\ell \ge 3\). Moreover, \(\Omega_\ell = 4\sqrt{\eps(p_\ell)(\eps(p_\ell) + 10 g \rho_\ell)} \to 0\). Substituting \(\omega = \Omega_\ell\) and \(\rho'_\ell \le \rho_\ell\) into~\eqref{eq:arb-window} yields
\[
  \chi_{\le\Omega_\ell}(p_\ell)
  \ge \Phi_g\bigl(\rho_\ell, \eps(p_\ell)\bigr),
  \qquad
  \Phi_g(\rho, \eps)
  = \frac{(33/50)^2}{(33/100)\eps + (3 + 4g) g \rho} - \frac{1}{8(\eps + 10 g \rho)}.
\]
As \(\ell \to \infty\), continuity of \(\Phi_g\) at \((\rho, \eps) = (r, 0)\) gives
\[
  \Phi_g\bigl(\rho_\ell, \eps(p_\ell)\bigr)
  \longrightarrow \Phi_g(r, 0)
  = \frac{(33/50)^2}{(3 + 4g) g r} - \frac{1}{80 g r}.
\]
Hence for any \(c < \Phi_g(r, 0)\), eventually \(\chi_{\le\Omega_\ell}(p_\ell) \ge \Phi_g(\rho_\ell, \eps(p_\ell)) > c\), and when \(T > 0\),~\eqref{eq:fdt-prop} gives \(S^+_{\le\Omega_\ell}(p_\ell) > T c\).

For part~(2), at \(p_\ell = e_{j_\ell}\) we have \(p_\ell \ne 0\) and \(\eps(e_{j_\ell}) = 2(1 - \cos(2\pi/\ell)) \le (2\pi/\ell)^2 \to 0\) (using \(1 - s^2/2 \le \cos s\)). Hence \(\Omega_\ell \to 0\). For any \(\delta > 0\), eventually \(\Omega_\ell < \delta\); applying Theorem~\ref{thm:uniform}(2) at \(T = 0\) gives \(\chi_{\le\Omega_\ell}(p_\ell) \ge 3/(10 h) > 0\), so the positive-transition argument of Section~\ref{subsec:ground-exc} produces a ground-to-excited transition with \(0 < E_k - E_i \le \Omega_\ell < \delta\) and \(\abs{B_{ik}(p_\ell)}^2 > 0\).

For part~(3), fix \(\ell \ge 3\), \(j \in \{0, 1, 2\}\), \(N = \ell^3\), \(p = e_j\), \(T = g/2^{18}\), and \(s = 2\pi/\ell\). Then \(\rho = 1\), \(p \ne 0\), \(T > 0\), and \(\eps(e_j) \le s^2\). Since \(h = \eps(e_j) + 10 g \le s^2 + 10 g\), monotonicity of the square root gives
\[
  0 < \Omega = 4\sqrt{\eps(e_j)(\eps(e_j) + 10 g)} \le 4\abs{s}\sqrt{s^2 + 10 g},
\]
and Theorem~\ref{thm:uniform}(2) directly yields \(S^+_{\le\Omega}(e_j) \ge 239 T / (200 h)\).
\end{proof}

\section{Discussion}\label{sec:discussion}

\subsection{Bogoliubov scaling across the Brillouin zone}\label{subsec:bog-scale}

It is instructive to compare Theorems~\ref{thm:uniform}--\ref{thm:infrared} against both the exact noninteracting Bose gas (\(g = 0, T = 0\)) and weak-coupling Bogoliubov theory~\cite{bogoliubov1947,vos2001}. In the ideal canonical ground state at \(g = T = 0\), applying \(B_p\) (\(p \ne 0\)) excites a single boson from \(k = 0\) to momentum \(-p\) with excitation energy \(\eps_p\) and squared matrix element \(N\). In our two-orientation convention~\eqref{eq:int-def}, this gives exact susceptibility \(\chi^{\mathrm{ideal}}(p) = 2/\eps_p\) (or \(1/\eps_p\) in the single-orientation convention) and saturates the \(f\)-sum rule at \(2N\eps_p\). In weak-coupling Bogoliubov theory, the collective dispersion is \(E_{\mathrm{Bog}}(p) = \sqrt{\eps_p(\eps_p + 2 g \rho)}\), and the static susceptibility is \(\chi^{\mathrm{Bog}}(p) \approx 2 / (\eps_p + 2 g\rho)\) in the two-orientation normalization (equivalently \(1/(\eps_p + 2 g \rho)\) for one orientation).

Our rigorous lower bounds match this functional structure uniformly across the entire Brillouin zone on every finite cubic torus \(\ell \ge 3\):
\begin{itemize}
  \item \emph{Infrared phonon regime (\(\eps_p \ll 10 g\rho\)).} Here \(h \approx 10 g\rho\), so the certified window \(\Omega(p) \approx 4\sqrt{10 g\rho\, \eps_p}\) scales linearly with the periodic Brillouin-zone wave number \(\abs{\theta}_{\mathrm{BZ}} = \operatorname{dist}(\theta, 2\pi\Z^3)\), matching the acoustic phonon scale \(c_s \abs{\theta}_{\mathrm{BZ}}\) up to a universal numerical factor. Simultaneously, along any fixed-coupling, fixed-target-density infrared sequence, Theorem~\ref{thm:infrared}(1) guarantees that \(\chi_{\le\Omega_\ell}(p_\ell)\) eventually exceeds every fixed \(c < C_*(g, r) = (33/50)^2 / [(3 + 4g) g r] - 1/(80 g r)\) even as \(\Omega_\ell \to 0\), and at \(T > 0\) that \(S^+_{\le\Omega_\ell}(p_\ell)\) eventually exceeds \(T c\) inside that shrinking window; in the subsequent weak-coupling limit \(g \downarrow 0\), the normalized threshold \(10 g r\, C_*(g, r) = (1089/250)/(3 + 4g) - 1/8\) approaches \(1327/1000 = 1.327\) (exceeding \(1.3269999\) throughout \(0 < g \le 2^{-26}\)).
  \item \emph{Single-particle recoil regime (\(\eps_p \gg 10 g\rho\)).} Near the Brillouin-zone boundary (\(\eps_p\) up to \(12\)), \(h \approx \eps_p\), so \(\Omega(p) \approx 4\eps_p\) tracks the lattice recoil energy and \(\chi_{\le\Omega}(p) \ge 239/(200 h) \approx 1.195/\eps_p\) retains nearly \(60\%\) of the exact zero-temperature ideal-gas susceptibility \(2/\eps_p\) (and the single-orientation bound \(239/(400 h) \approx 0.5975/\eps_p\) retains the same fraction of \(1/\eps_p\)).
\end{itemize}

Whereas the companion canonical-BEC analysis certified macroscopic \(k = 0\) occupancy, equal-time one-body coherence, static superfluid stiffness, and the spatially uniform (\(q = 0\)) optical Drude weight on the wedge~\eqref{eq:intro-wedge}, the present theorems establish that canonical Bose--Einstein condensation also locks a macroscopic fraction of the finite-momentum density response into the Bogoliubov frequency band at every \(p \ne 0\), including commensurate unit filling \(\rho = 1\). At unit filling, strong repulsion \(U/t > U_c/t \approx 29.34\)~\cite{cps2007} opens a Mott gap that suppresses low-frequency density fluctuations; Theorem~\ref{thm:infrared}(3) contrasts directly with that insulating behavior by guaranteeing strictly positive thermal structure factor weight inside \(0 < \Delta E \le 4\abs{s}\sqrt{s^2 + 10g}\) at fixed \(T = g/2^{18} > 0\) on every finite cubic box.

\subsection{Bragg spectroscopy in optical lattices}\label{subsec:bragg}

Two-photon Bragg spectroscopy applies a weak traveling optical lattice potential \(V_{\mathrm{Bragg}}(x, t) \propto \cos(\theta \cdot x - \omega t)\). In the linear-response regime for appropriate pulse durations, projection onto the lowest Bloch band couples this perturbation directly to the lattice Fourier density operator \(B_p\) up to the Wannier form factor~\cite{stenger1999,sk1999,ozeri2005,rey2005}. By linear response and the fluctuation--dissipation theorem~\cite{kubo1966,brunello2001}, at positive temperature \(T > 0\) the net momentum and energy transfer rates at wave vector \(\theta\) and frequency \(\omega > 0\) are governed by the asymmetry \(S(p, \omega) - S(-p, -\omega) = (1 - \ee^{-\omega/T}) S(p, \omega)\) weighted by the transferred momentum and energy, approaching \(S(p, \omega)\) as \(T \downarrow 0\). Integrating \((S(p, \omega) - S(-p, -\omega))/\omega\) over \(0 < \omega \le \Omega\) recovers the windowed static susceptibility \(\chi_{\le\Omega}(p)\), up to the factor of \(2\) relating two-orientation and single-orientation conventions resolved in Theorem~\ref{thm:uniform}(3).

In optical-lattice experiments, momentum-resolved Bragg spectroscopy has mapped the phonon-to-recoil excitation branch of superfluid bosons in two- and three-dimensional lattices~\cite{ernst2010} and probed collective excitations in three-dimensional cubic lattices, including amplitude-mode driving beyond linear response~\cite{bissbort2011}. Nonzero-momentum Bragg scattering has likewise resolved the evolution of the linear density response across the superfluid-to-Mott transition in one-dimensional lattice gases~\cite{clement2009}; see~\cite{rb2004,huber2007} for theoretical lattice structure-factor analyses. Theorems~\ref{thm:uniform} and~\ref{thm:infrared} provide a rigorous microscopic benchmark for the three-dimensional weak-coupling superfluid regime: combining the proved low-frequency lower bound \(\chi_{\le\Omega}(p) \ge 239/(200h)\) with the \(f\)-sum-rule tail bound \(\chi_{>\Omega}(p) \le 2\eps_p/\Omega^2 = 1/(8h)\) shows that at any filling \(0 < \rho \le 2\) (including \(\rho = 1\)), at least \(239/264 > 90\%\) of the total inelastic static density susceptibility \(\chi_{\le\infty}(p)\) lies inside the Bogoliubov band \(0 < \omega \le 4\sqrt{\eps_p(\eps_p + 10 g\rho)}\), while at fixed positive temperature \(0 < T \le 2^{-18} g \rho\) the integrated positive-frequency structure factor \(S^+_{\le\Omega}(p)\) obeys the absolute thermal lower bound \(239 T/(200 h)\) at every nonzero wave vector.

\subsection{Open problems}\label{subsec:open}

Several open problems lie beyond the bounds proved here:
\begin{enumerate}
  \item \emph{Lower bounds on excitation energies.} Theorem~\ref{thm:window}(2) gives an \emph{upper} bound \(\sqrt{(50/33)\eps_p h}\) on the lowest density-active excitation energy at \(T = 0\), leaving open a matching \emph{lower} bound \(\ge c \sqrt{\eps_p(\eps_p + g\rho)}\), isolation of a sharp quasiparticle pole, and determination of the sound velocity.
  \item \emph{Thermodynamic convergence of dynamical response.} Proving that the finite-volume spectral measures \(S_\ell(p_\ell, \mathrm{d}\omega)\) and windowed responses \(\chi_{\le\Omega_\ell}(p_\ell)\) converge as \(\ell \to \infty\) (rather than merely obeying eventual lower bounds as in Theorem~\ref{thm:infrared}(1)) remains open at fixed interaction strength.
  \item \emph{Larger couplings toward the Mott transition.} The weak-coupling upper bounds \(g \le 2^{-26}\) and \(T \le 2^{-18} g\rho\) come from the canonical condensation proof. Because Sections~\ref{sec:spectral}--\ref{sec:bounds} are modular, any extension of both the energy upper bound~\eqref{eq:weak-energy} and a uniform condensate margin \(q_0 \ge q_* > 1/2\) to larger \(g\) and \(T\) feeds directly into Proposition~\ref{prop:dual} and Lemma~\ref{lem:optimize}, yielding positive Bogoliubov-window bounds once \(r = \omega/\sqrt{\eps_p h}\) is large enough relative to \(2 q_* - 1\).
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All seventeen theorem statements underlying Propositions~\ref{prop:model}--\ref{prop:spectral} and Theorems~\ref{thm:general}--\ref{thm:infrared} have been formally proved and mechanically verified in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the Lake package \code{bh_density_response}, publicly released under Apache-2.0 at \url{https://github.com/takkyu2/bh-density-response-lean} (commit \code{602fdd2}) and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25696039}. Every analytical constant is proved with exact rational arithmetic inside Lean; no external mathematical-physics theorem, floating-point approximation, or numerical simulation enters any proof.

\subsection{Theorem concordance}\label{subsec:concordance}

The independent specification file \code{Challenge.lean} (275 physical lines, 13,605 bytes) imports only \code{Mathlib}, declares 42 model definitions in the \code{BH} and \code{BH.Response} namespaces (encoding physical side length \(\ell = L + 3 \ge 3\)) and proves the auxiliary Hermiticity lemma \code{BH.H_hermitian}, giving 43 named model declarations in total, and places one intentional \code{:= by sorry} slot at each of the seventeen comparison targets listed in \code{comparator.json}. The proof entry point \code{Solution.lean} (180 lines) never imports \code{Challenge.lean}; it builds from 36 implementation modules under \code{BH/} (19 adapted from \code{cubic-bose-hubbard-bec-lean}~\cite{misaki2026bhbec}, of which 17 match byte-for-byte, together with 17 new density-response modules). Across the package there are 40 Lean \code{module} files totaling 50,847 physical lines (longest file \code{BH/PairedPaths.lean} at 4,143 lines), within a 76-file standalone repository occupying 2,172,947 bytes (2.07~MiB, excluding \code{.git} and \code{.lake}).

Table~\ref{tab:concordance} maps every public Lean target in \code{BH.Response} to the corresponding statement in Sections~\ref{sec:model}--\ref{sec:bounds}, and Table~\ref{tab:modules} indexes the 17 new density-response modules and principal internal declarations.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between the seventeen public comparison targets in \code{Challenge.lean} and \code{Solution.lean} (namespace \code{BH.Response}) and the manuscript statements.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Manuscript statement & Lean target (\code{BH.Response.*}) & Primary implementation modules\\
\midrule
Proposition~\ref{prop:model}(1) & \code{full_sector} & \code{Model}, \code{Equilibrium}, \code{Sectors}\\
Proposition~\ref{prop:model}(1)--(2) & \code{physical_model} & \code{Model}, \code{Equilibrium}, \code{Physical}\\
Proposition~\ref{prop:model}(3) & \code{canonical_state} & \code{Model}, \code{Equilibrium}\\
Proposition~\ref{prop:spectral}(1) & \code{density_mode} & \code{ResponseModel}, \code{Fourier}, \code{Interpretation}\\
Proposition~\ref{prop:spectral}(2) & \code{sum_rule} & \code{Spectral}, \code{DensitySum}, \code{Consequences}\\
Proposition~\ref{prop:spectral}(3) & \code{basis_independence} & \code{Covariance}\\
Theorem~\ref{thm:general} & \code{general_response} & \code{Contact}, \code{Window}, \code{Consequences}\\
Theorem~\ref{thm:uniform}(1) & \code{contact_and_order} & \code{PairForms}, \code{Consequences}, \code{Window}, \code{Displacements}\\
Theorem~\ref{thm:uniform}(2) & \code{density_response}, \code{positive_frequency}, \code{sharpened} & \code{Spectral}, \code{PairControl}, \code{SkewContact}, \code{AntiTransfer}, \code{Window}\\
Theorem~\ref{thm:uniform}(3) & \code{single_channel} & \code{Covariance}, \code{Channels}, \code{Window}\\
Theorem~\ref{thm:window}(1) & \code{arbitrary_window} & \code{Spectral}, \code{AntiTransfer}, \code{Window}\\
Theorem~\ref{thm:window}(2) & \code{ground_excitation} & \code{Window}\\
Theorem~\ref{thm:infrared}(1) & \code{infrared_response} & \code{Infrared}, \code{Window}\\
Theorem~\ref{thm:infrared}(2) & \code{fundamental} & \code{Interpretation}, \code{Infrared}\\
Theorem~\ref{thm:infrared}(3) & \code{unit_filling} & \code{Interpretation}, \code{Physical}, \code{Window}\\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Overview of the 17 new density-response Lean modules under \code{BH/} and their correspondence to Sections~\ref{sec:model}--\ref{sec:bounds}. The 19 adapted core modules (\code{BH/Model.lean}, \code{BH/Equilibrium.lean}, and \code{BH/TwoTime.lean}--\code{BH/Displacements.lean}) supply the canonical Hamiltonian, one-body Gram bounds, energy upper bound \code{Scale.kinetic_thermal}, and condensation theorem \code{Scale.condensation}.}
\label{tab:modules}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Module (\code{BH/*.lean}) & Principal definitions and lemmas\\
\midrule
Sections~\ref{sec:model}, \ref{sec:bounds} & \code{ResponseModel}, \code{Physical} & \code{rotated_density}, \code{amplitude_formula}, \code{symmetric_isometry}, \code{complex_symmetric}, \code{unit_thermal}\\
Sections~\ref{sec:spectral}, \ref{sec:contact} & \code{Fourier}, \code{Spectral}, \code{DensitySum}, \code{Consequences} & \code{phase_sum}, \code{edge_cost}, \code{epsilon_pos}, \code{cut_pair}, \code{density_dual}, \code{fluctuation}, \code{density_fsum}, \code{imbalance_bounds}, \code{density_first}, \code{full_contact}\\
Section~\ref{sec:contact} & \code{KineticSum}, \code{Contact}, \code{PairForms}, \code{PairControl}, \code{SkewContact}, \code{AntiTransfer} & \code{gain_bracket}, \code{kinetic_parts}, \code{constant_contact}, \code{entry_eq}, \code{contact_compare}, \code{transfer_bound}, \code{four_gram}, \code{four_young}, \code{weak_contact}, \code{edgeGram_mass}, \code{direct_bound}, \code{exchange_bound}, \code{anti_identity}, \code{loss_nn}, \code{anti_kinetic}, \code{probe_bound}\\
Sections~\ref{sec:spectral}, \ref{sec:bounds} & \code{Window}, \code{Interpretation}, \code{Infrared}, \code{Covariance}, \code{Channels} & \code{optimize}, \code{contrast_pos}, \code{variational_window}, \code{optimized}, \code{simple_bound}, \code{strong_window}, \code{narrow_window}, \code{active_pair}, \code{tight_ground}, \code{self_inverse}, \code{step_upper}, \code{canonical_rounding}, \code{shrinking_window}, \code{overlap_support}, \code{overlap_prob}, \code{reweight_conj}, \code{complex_weight}, \code{channel_double}, \code{one_orientation}\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Verification record}\label{subsec:verif-record}

As documented in \code{docs/Verification.md} of \code{bh-density-response-lean}, complete mechanical verification was executed on 2026-12-26 UTC on Linux x86-64 (Python~3.12.3, single-threaded Lean workers, \code{VERIFY_JOBS=4}) in two sequential stages:
\begin{enumerate}
  \item \emph{Single-pass clean build, interface audit, and exact two-body check (\code{scripts/verify.sh}):} validated package metadata, verbatim official Apache-2.0 \code{LICENSE} text (SHA-256 \code{cfc7749b...bc523d30}), pinned dependencies (9 packages), \code{module} headers, file-size and line-count limits, prohibited tokens, and import-graph reachability (\code{scripts/check.py}); compiled \code{Challenge} (emitting only the 17 expected \code{sorry} warnings at the statement slots) and \code{Solution} plus all 36 \code{BH/} modules (zero warnings) once from an empty build directory (5~min~34.01~s wall time, exit~0, GNU time max RSS 8,140,608~KiB, peak sampled process-tree RSS 13,324,008~KiB); and ran four parallel checks against saved reference outputs: \code{Axioms.lean} (\code{checks/axioms.txt}), an independently restated namespace \code{Independent} filling all 17 slots via \code{scripts/restate.py} (\code{checks/restated.txt}), \code{scripts/Interface.lean} auditing all 8,035 local kernel declarations in \code{Solution} (6,358 theorems and 1,504 definitions) and all 49 non-slot declarations in \code{Challenge} with exact body agreement across all 43 named model declarations (\code{checks/interface.txt}), and an independent exact integer two-body coordinate check in \code{scripts/two_body.py} covering all 89 nonzero momenta on \(\ell = 3\) and \(\ell = 4\) (\code{checks/two_body.txt}). All 17 public targets and all 17 restated targets depend solely on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}.
  \item \emph{Dual-kernel Lake Comparator replay (\code{scripts/compare.sh}):} verified that the committed \code{comparator.json} omits \code{external_kernels}, generated a temporary configuration enabling \code{con-ron --jobs=2 --verified} (v4.37.0-rc2, SHA-256 \code{ef724495...287d5de}), and ran \code{lake comparator} (2~min~26.22~s wall time, exit~0, GNU time max RSS 1,086,280~KiB, peak sampled process-tree RSS 7,860,156~KiB). Both \code{con-ron} (accepting all 62,312 exported declarations) and Lean's default kernel independently accepted all seventeen comparison targets.
\end{enumerate}
For the standalone repository (\code{602fdd2}), subsequent packaging edited only five single-line Lean comments (leaving 100\% of executable Lean code across all 40 \code{.lean} files byte-for-byte identical to the verified Linux build, with \code{Challenge.lean} and \code{Solution.lean} completely untouched) and replaced the repository documentation with the English release suite. The SHA-256 digests of the 40 Lean files (\code{lean-sha256}) and of all 62 verification inputs (\code{inputs-sha256}) on the standalone tree are, respectively,
\[
\begin{gathered}
  \text{\small\code{a53e655ebb61c3677c4ff036abca72c3db50dd55cc6f7280cb9e0d5afaef003b}},\\
  \text{\small\code{1c5b93eb7ffe47b347f67769a05d9e4fadf819bd75ca44029c66d8f65005a29c}}.
\end{gathered}
\]
Prior to packaging, the Linux VM timed run was recorded on the 61-input tree with digests \code{243dcc37...605fe4} (\code{lean-sha256}) and \code{d23bb742...3a9610} (\code{inputs-sha256}). Static source checks, manifest verification, and the two-body integer audit all pass on the standalone tree.

\par\smallskip\noindent\emph{Scope of verification.}\enspace
The record above reports local self-assessment on a Linux x86-64 host (together with local \code{PalomarSubmission} static preflight) rather than hosted registry execution or independent peer review. The prose exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} explains the formalized mathematics and carries no separate machine certification independent of the Lean proof terms.


\begin{thebibliography}{99}
\raggedright
\small
\setlength{\itemsep}{0.06\baselineskip}
\interlinepenalty=10000

\bibitem{bogoliubov1947}
N.~N.~Bogoliubov,
\emph{On the theory of superfluidity}.
Journal of Physics USSR \textbf{11}, 23--32 (1947).

\bibitem{feynman1954}
R.~P.~Feynman,
\emph{Atomic theory of the two-fluid model of liquid helium}.
Physical Review \textbf{94}, 262--277 (1954).
\href{https://doi.org/10.1103/PhysRev.94.262}{doi:10.1103/PhysRev.94.262}.

\bibitem{hm1965}
P.~C.~Hohenberg and P.~C.~Martin,
\emph{Microscopic theory of superfluid helium}.
Annals of Physics \textbf{34}, 291--359 (1965).
\href{https://doi.org/10.1016/0003-4916(65)90280-0}{doi:10.1016/0003-4916(65)90280-0}.

\bibitem{stringari1992}
S.~Stringari,
\emph{Sum rules for density and particle excitations in Bose superfluids}.
Physical Review B \textbf{46}, 2974--2984 (1992).
\href{https://doi.org/10.1103/PhysRevB.46.2974}{doi:10.1103/PhysRevB.46.2974}.

\bibitem{fwgf1989}
M.~P.~A.~Fisher, P.~B.~Weichman, G.~Grinstein and D.~S.~Fisher,
\emph{Boson localization and the superfluid-insulator transition}.
Physical Review B \textbf{40}, 546--570 (1989).
\href{https://doi.org/10.1103/PhysRevB.40.546}{doi:10.1103/PhysRevB.40.546}.

\bibitem{jaksch1998}
D.~Jaksch, C.~Bruder, J.~I.~Cirac, C.~W.~Gardiner and P.~Zoller,
\emph{Cold bosonic atoms in optical lattices}.
Physical Review Letters \textbf{81}, 3108--3111 (1998).
\href{https://doi.org/10.1103/PhysRevLett.81.3108}{doi:10.1103/PhysRevLett.81.3108}.

\bibitem{greiner2002}
M.~Greiner, O.~Mandel, T.~Esslinger, T.~W.~H\"ansch and I.~Bloch,
\emph{Quantum phase transition from a superfluid to a Mott insulator in a gas of ultracold atoms}.
Nature \textbf{415}, 39--44 (2002).
\href{https://doi.org/10.1038/415039a}{doi:10.1038/415039a}.

\bibitem{stenger1999}
J.~Stenger, S.~Inouye, A.~P.~Chikkatur, D.~M.~Stamper-Kurn, D.~E.~Pritchard and W.~Ketterle,
\emph{Bragg spectroscopy of a Bose-Einstein condensate}.
Physical Review Letters \textbf{82}, 4569--4573 (1999).
\href{https://doi.org/10.1103/PhysRevLett.82.4569}{doi:10.1103/PhysRevLett.82.4569}.

\bibitem{sk1999}
D.~M.~Stamper-Kurn, A.~P.~Chikkatur, A.~G\"orlitz, S.~Inouye, S.~Gupta, D.~E.~Pritchard and W.~Ketterle,
\emph{Excitation of phonons in a Bose-Einstein condensate by light scattering}.
Physical Review Letters \textbf{83}, 2876--2879 (1999).
\href{https://doi.org/10.1103/PhysRevLett.83.2876}{doi:10.1103/PhysRevLett.83.2876}.

\bibitem{ozeri2005}
R.~Ozeri, N.~Katz, J.~Steinhauer and N.~Davidson,
\emph{Colloquium: Bulk Bogoliubov excitations in a Bose-Einstein condensate}.
Reviews of Modern Physics \textbf{77}, 187--205 (2005).
\href{https://doi.org/10.1103/RevModPhys.77.187}{doi:10.1103/RevModPhys.77.187}.

\bibitem{ernst2010}
P.~T.~Ernst, S.~G\"otze, J.~S.~Krauser, K.~Pyka, D.-S.~L\"uhmann, D.~Pfannkuche and K.~Sengstock,
\emph{Probing superfluids in optical lattices by momentum-resolved Bragg spectroscopy}.
Nature Physics \textbf{6}, 56--61 (2010).
\href{https://doi.org/10.1038/nphys1476}{doi:10.1038/nphys1476}.

\bibitem{bissbort2011}
U.~Bissbort, S.~G\"otze, Y.~Li, J.~Heinze, J.~S.~Krauser, M.~Weinberg, C.~Becker, K.~Sengstock and W.~Hofstetter,
\emph{Detecting the amplitude mode of strongly interacting lattice bosons by Bragg scattering}.
Physical Review Letters \textbf{106}, 205303 (2011).
\href{https://doi.org/10.1103/PhysRevLett.106.205303}{doi:10.1103/PhysRevLett.106.205303}.

\bibitem{misaki2026bhbec}
K.~Misaki,
\emph{Bose--Einstein Condensation, Superfluid Stiffness, and Optical Drude Weight in the Three-Dimensional Bose--Hubbard Model (Lean~4 Formalization)},
version 1.0.0, Zenodo (2026).
\href{https://doi.org/10.5281/zenodo.25576091}{doi:10.5281/zenodo.25576091}.

\bibitem{cps2007}
B.~Capogrosso-Sansone, N.~V.~Prokof'ev and B.~V.~Svistunov,
\emph{Phase diagram and thermodynamics of the three-dimensional Bose-Hubbard model}.
Physical Review B \textbf{75}, 134302 (2007).
\href{https://doi.org/10.1103/PhysRevB.75.134302}{doi:10.1103/PhysRevB.75.134302}.

\bibitem{bogoliubov1962}
N.~N.~Bogoliubov,
\emph{Quasimittelwerte in Problemen der statistischen Mechanik}.
Physikalische Abhandlungen aus der Sowjetunion \textbf{6}, 1 (1962).

\bibitem{wagner1966}
H.~Wagner,
\emph{Long-wavelength excitations and the Goldstone theorem in many-particle systems with ``broken symmetries''}.
Zeitschrift f\"ur Physik \textbf{195}, 273--299 (1966).
\href{https://doi.org/10.1007/BF01325630}{doi:10.1007/BF01325630}.

\bibitem{ps1991}
L.~Pitaevskii and S.~Stringari,
\emph{Uncertainty principle, quantum fluctuations, and broken symmetries}.
Journal of Low Temperature Physics \textbf{85}, 377--388 (1991).
\href{https://doi.org/10.1007/BF00682193}{doi:10.1007/BF00682193}.

\bibitem{bijl1940}
A.~Bijl,
\emph{The lowest wave function of the symmetrical many particles system}.
Physica \textbf{7}, 869--886 (1940).
\href{https://doi.org/10.1016/0031-8914(40)90166-5}{doi:10.1016/0031-8914(40)90166-5}.

\bibitem{placzek1952}
G.~Placzek,
\emph{The scattering of neutrons by systems of heavy nuclei}.
Physical Review \textbf{86}, 377--388 (1952).
\href{https://doi.org/10.1103/PhysRev.86.377}{doi:10.1103/PhysRev.86.377}.

\bibitem{dls1978}
F.~J.~Dyson, E.~H.~Lieb and B.~Simon,
\emph{Phase transitions in quantum spin systems with isotropic and nonisotropic interactions}.
Journal of Statistical Physics \textbf{18}, 335--383 (1978).
\href{https://doi.org/10.1007/BF01106729}{doi:10.1007/BF01106729}.

\bibitem{kls1988}
T.~Kennedy, E.~H.~Lieb and B.~S.~Shastry,
\emph{The XY model has long-range order for all spins and all dimensions greater than one}.
Physical Review Letters \textbf{61}, 2582--2584 (1988).
\href{https://doi.org/10.1103/PhysRevLett.61.2582}{doi:10.1103/PhysRevLett.61.2582}.

\bibitem{alssy2004}
M.~Aizenman, E.~H.~Lieb, R.~Seiringer, J.~P.~Solovej and J.~Yngvason,
\emph{Bose-Einstein quantum phase transition in an optical lattice model}.
Physical Review A \textbf{70}, 023612 (2004).
\href{https://doi.org/10.1103/PhysRevA.70.023612}{doi:10.1103/PhysRevA.70.023612}.

\bibitem{lssy2005}
E.~H.~Lieb, R.~Seiringer, J.~P.~Solovej and J.~Yngvason,
\emph{The Mathematics of the Bose Gas and Its Condensation}.
Oberwolfach Seminars \textbf{34}, Birkh\"auser, Basel (2005).
\href{https://doi.org/10.1007/b137508}{doi:10.1007/b137508}.

\bibitem{gn1964}
J.~Gavoret and P.~Nozi\`eres,
\emph{Structure of the perturbation expansion for the Bose liquid at zero temperature}.
Annals of Physics \textbf{28}, 349--399 (1964).
\href{https://doi.org/10.1016/0003-4916(64)90200-3}{doi:10.1016/0003-4916(64)90200-3}.

\bibitem{ds1992}
F.~Dalfovo and S.~Stringari,
\emph{Static response function for longitudinal and transverse excitations in superfluid helium}.
Physical Review B \textbf{46}, 13991--13996 (1992).
\href{https://doi.org/10.1103/PhysRevB.46.13991}{doi:10.1103/PhysRevB.46.13991}.

\bibitem{vos2001}
D.~van Oosten, P.~van der Straten and H.~T.~C.~Stoof,
\emph{Quantum phases in an optical lattice}.
Physical Review A \textbf{63}, 053601 (2001).
\href{https://doi.org/10.1103/PhysRevA.63.053601}{doi:10.1103/PhysRevA.63.053601}.

\bibitem{rb2004}
R.~Roth and K.~Burnett,
\emph{Dynamic structure factor of ultracold Bose and Fermi gases in optical lattices}.
Journal of Physics B: Atomic, Molecular and Optical Physics \textbf{37}, 3893--3907 (2004).
\href{https://doi.org/10.1088/0953-4075/37/19/009}{doi:10.1088/0953-4075/37/19/009}.

\bibitem{rey2005}
A.~M.~Rey, P.~B.~Blakie, G.~Pupillo, C.~J.~Williams and C.~W.~Clark,
\emph{Bragg spectroscopy of ultracold atoms loaded in an optical lattice}.
Physical Review A \textbf{72}, 023407 (2005).
\href{https://doi.org/10.1103/PhysRevA.72.023407}{doi:10.1103/PhysRevA.72.023407}.

\bibitem{huber2007}
S.~D.~Huber, E.~Altman, H.~P.~B\"uchler and G.~Blatter,
\emph{Dynamical properties of ultracold bosons in an optical lattice}.
Physical Review B \textbf{75}, 085106 (2007).
\href{https://doi.org/10.1103/PhysRevB.75.085106}{doi:10.1103/PhysRevB.75.085106}.

\bibitem{lean4}
L.~de Moura and S.~Ullrich,
\emph{The Lean 4 theorem prover and programming language}.
In \emph{Automated Deduction -- CADE 28}, Lecture Notes in Computer Science \textbf{12699}, Springer, 625--635 (2021).
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.

\bibitem{mathlib}
The mathlib Community,
\emph{The Lean mathematical library}.
In \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs}, ACM, 367--381 (2020).
\href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.

\bibitem{kubo1966}
R.~Kubo,
\emph{The fluctuation-dissipation theorem}.
Reports on Progress in Physics \textbf{29}, 255--284 (1966).
\href{https://doi.org/10.1088/0034-4885/29/1/306}{doi:10.1088/0034-4885/29/1/306}.

\bibitem{brunello2001}
A.~Brunello, F.~Dalfovo, L.~Pitaevskii, S.~Stringari and F.~Zambelli,
\emph{Momentum transferred to a trapped Bose-Einstein condensate by stimulated light scattering}.
Physical Review A \textbf{64}, 063614 (2001).
\href{https://doi.org/10.1103/PhysRevA.64.063614}{doi:10.1103/PhysRevA.64.063614}.

\bibitem{clement2009}
D.~Cl\'ement, N.~Fabbri, L.~Fallani, C.~Fort and M.~Inguscio,
\emph{Exploring correlated 1D Bose gases from the superfluid to the Mott-insulator state by inelastic light scattering}.
Physical Review Letters \textbf{102}, 155301 (2009).
\href{https://doi.org/10.1103/PhysRevLett.102.155301}{doi:10.1103/PhysRevLett.102.155301}.

\end{thebibliography}
\end{document}